%% file: main.tex
\documentclass[11pt,a4paper,oneside]{book}

\usepackage[a4paper,textwidth=15cm,top=3cm,bottom=3cm,headsep=1cm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage[table]{xcolor}
\usepackage{booktabs,microtype,graphicx,fancyvrb,newunicodechar,xltabular,array}
\usepackage{titlesec,fancyhdr}
\usepackage[most]{tcolorbox}
\newunicodechar{⁻}{\ensuremath{^{-}}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{✝}{\ensuremath{^\dagger}}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{ₐ}{\ensuremath{_a}}
\newunicodechar{ρ}{\ensuremath{\rho}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{∪}{\ensuremath{\cup}}

\fvset{fontsize=\small,xleftmargin=1.5em}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{linkblue}{RGB}{20,70,150}
\definecolor{accent}{RGB}{31,95,168}
\definecolor{boxbg}{RGB}{241,245,251}
\definecolor{twinrow}{RGB}{244,247,252}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\titleformat{\chapter}[display]
  {\normalfont\Huge\bfseries\raggedright}
  {\large\scshape\color{accent}Chapter \thechapter}
  {0.6em}
  {\titlerule[0.6pt]\vspace{0.7em}}
  [\vspace{0.2em}]
\titlespacing*{\chapter}{0pt}{0pt}{2.5em}
\titleformat{\section}{\normalfont\Large\bfseries\color{accent}}{\thesection}{0.8em}{}
\titlespacing*{\section}{0pt}{2.2em}{1em}

\renewcommand{\chaptermark}[1]{\markboth{#1}{}}
\renewcommand{\sectionmark}[1]{}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\tcbset{thmbox/.style={breakable,enhanced,colback=boxbg,colframe=boxbg,boxrule=0pt,
  borderline west={2pt}{0pt}{accent},arc=0pt,outer arc=0pt,left=8pt,right=8pt,top=4pt,bottom=4pt,
  before skip=1em,after skip=1em}}
\tcbset{defbox/.style={breakable,enhanced,colback=white,colframe=accent!35,boxrule=0.5pt,
  arc=1pt,left=8pt,right=8pt,top=4pt,bottom=4pt,before skip=1em,after skip=1em}}
\tcolorboxenvironment{theorem}{thmbox}
\tcolorboxenvironment{proposition}{thmbox}
\tcolorboxenvironment{lemma}{thmbox}
\tcolorboxenvironment{corollary}{thmbox}
\tcolorboxenvironment{conjecture}{thmbox}
\tcolorboxenvironment{definition}{defbox}

\newenvironment{twintable}[2]
  {\par\medskip\renewcommand{\arraystretch}{1.45}\rowcolors{2}{twinrow}{white}%
   \xltabular{\textwidth}{>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
   \toprule\rowcolor{white}\textbf{#1} & \textbf{#2}\\\midrule\endfirsthead
   \toprule\rowcolor{white}\textbf{#1} & \textbf{#2}\\\midrule\endhead
   \bottomrule\endfoot}
  {\endxltabular\par}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}

\title{Transcendence in Positive Characteristic, From the Beginning}
\author{Aleksandar Todorov}
\date{26 December 2026}
\hypersetup{
  pdftitle={Transcendence in Positive Characteristic, From the Beginning},
  pdfauthor={Aleksandar Todorov},
  pdfsubject={These notes aim to explain transcendence in positive characteristic from the beginning, for readers who know high school mathematics. They are organized around an analogy between the integers and polynomials over a finite field, under which e and 2πi correspond to the value at 1 and the period of the Carlitz exponential. Starting from this analogy, we develop the background needed to state and explain recent results on Drinfeld modules. These include the algebraic independence of the analogues of e and π, Ax-Schanuel theorems, Denis's conjecture with derivatives, and a weak form of the Zilber-Pink conjecture. The notes include worked examples, figures and complete proofs of the elementary steps, and they end with an account of how the results were checked by computer.}
}

\begin{document}

\frontmatter
\begin{titlepage}
\centering
\vspace*{3cm}
{\Huge\bfseries Transcendence in\\[0.3em] Positive Characteristic,\\[0.3em] From the Beginning\par}
\vspace{1.5cm}
{\Large Aleksandar Todorov\par}
\vspace{0.6cm}
{\large 26 December 2026\par}
\vfill
\end{titlepage}
\input{chapters/00-preface}
\tableofcontents

\mainmatter
\input{chapters/01-analogy}
\input{chapters/02-precisely}

\input{chapters/03-expansions}
\input{chapters/04-algebraic}
\input{chapters/05-schanuel}
\input{chapters/06-carlitz}
\input{chapters/07-drinfeld}
\input{chapters/08-derivatives}
\input{chapters/09-ax}
\input{chapters/10-unified}
\input{chapters/11-intersections}
\input{chapters/12-lean}

\backmatter
\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}

%% file: chapters/00-preface.tex
\chapter*{Preface}
\addcontentsline{toc}{chapter}{Preface}
\markboth{Preface}{}

These notes explain a part of number theory from the beginning. The subject is transcendence, which asks which numbers are solutions of polynomial equations with rational coefficients, and which algebraic relations can hold among numbers such as $e$ and $\pi$. Most of the notes are about the twin of these questions in a second kind of arithmetic, built from polynomials over finite fields, which mathematicians call positive characteristic.

The notes grew out of a research project in which AI agents work on open problems under the direction of the author. Its papers \cite{todorov2026factorial,todorov2026ax,todorov2026unified,todorov2026wzp} are all formalized in the proof assistant Lean. Research papers are usually written for specialists, and they assume many pages of background that most readers have never seen. The aim of these notes is to supply that background and to explain the results, why they are interesting and how they fit together.

The reader we have in mind knows the mathematics of high school, such as fractions, polynomials, the binomial theorem and the number $\pi$. Everything else is introduced when it is first needed. Each new idea comes with examples that can be checked by hand, and each important fact comes with a proof written out step by step. Where a proof needs tools far beyond the notes, we say so and give a reference.

The notes are organized around an analogy between two columns of a table. The left column holds the integers, the fractions, the real and complex numbers, and the numbers $e$ and $\pi$. The right column holds their twins in positive characteristic. Every chapter ends with the table as it stands, so that the reader can see the analogy grow.
\begin{itemize}
\item Chapters~1 to~5 build both columns up to the exponential function. They end with Schanuel's conjecture, which describes all algebraic relations among values of the exponential function, and with its consequences for $e$ and $\pi$.
\item Chapters~6 to~8 construct the twins of $e$ and $\pi$ from the Carlitz exponential, introduce Drinfeld modules, and add derivatives, which exist only in the right column.
\item Chapters~9 to~11 present recent results. They are Ax-Schanuel theorems for functions, one inequality that covers numbers and families at once, and the weak Zilber-Pink theorem on unlikely intersections.
\item Chapter~12 explains how these results were checked by computer.
\end{itemize}

These notes will grow as new results appear, and corrections and suggestions are welcome.

%% file: chapters/01-analogy.tex
\chapter{An analogy}\label{ch:analogy}

These notes are about numbers such as $e$ and $\pi$, and about a second, more abstract world, in which the same questions can be asked and sometimes answered. The subject is nonetheless hard to approach, because it rests on an analogy between the two worlds that is rarely written down for newcomers. Once the analogy is visible, many definitions that look strange at first become natural, and so this first chapter is devoted to it.

A first question to ask is why anyone should care about the second world at all. A mathematician might answer: why not? There are better answers, though. The second world is a finite counterpart of the integers. It is built from a finite set of numbers, and this finiteness makes many hard questions easier. The most famous example is the Riemann hypothesis, a prediction of how the prime numbers are spread out, stated by Bernhard Riemann in 1859. Its counterpart in the second world was proved by Andr\'e Weil in the 1940s, long before the original statement was settled. Proofs in this second world often suggest what a proof for the integers might look like. The second world also has uses outside mathematics: its arithmetic is built into every QR code, into the checksums that detect errors in data sent over the internet, and into the encryption that protects most web traffic.

As for the Riemann hypothesis itself, the original statement about the integers stayed open for more than 160 years, until Levent Alp\"oge announced a proof in November 2026 \cite{alpoge2026}. The proof was found with the help of the AI system Claude and checked line by line by a computer. These notes follow a similar approach. The results they describe were found with the help of AI, and so was much of the text. They are written for human readers, who we hope will read them together with an AI of their own and ask it about anything that is unclear.

\section{Two ways to divide}

The integers $\ldots,-2,-1,0,1,2,\ldots$ can be added, subtracted and multiplied, and the result is again an integer. If you remember from high school, division is different. The number $17$ cannot be divided by $5$ inside the integers, but it can be divided with a remainder,
\begin{equation*}
 17=3\cdot5+2.
\end{equation*}
The remainder $2$ is smaller than $5$. This is the whole point of division with remainder: the leftover piece is smaller than the number we divided by. But the result of dividing two integers is not necessarily an integer. In a sense, division is an operation that can ``escape'' the integers.

Polynomials behave in the same way. Two polynomials can be added, subtracted and multiplied, and the result is again a polynomial. Dividing $x^3+2x+1$ by $x^2+1$ gives
\begin{equation*}
 x^3+2x+1=x\cdot(x^2+1)+(x+1).
\end{equation*}
Here the remainder $x+1$ has degree $1$, which is smaller than the degree $2$ of $x^2+1$. For polynomials, the degree plays the role that size plays for integers.

This small observation is the start of the analogy. Much of what we know about integers can be proved using only division with remainder, and every such proof works for polynomials as well.

\section{Arithmetic with two numbers}

Every integer is either even or odd, and the sum of two integers is even or odd according to a simple rule. An even number plus an even number is even, an even number plus an odd number is odd, and an odd number plus an odd number is even. Products follow a similar rule. If we write $0$ for ``even'' and $1$ for ``odd'', these rules become two small tables.
\begin{equation*}
 \begin{array}{c|cc}
 + & 0 & 1\\\hline
 0 & 0 & 1\\
 1 & 1 & 0
 \end{array}
 \qquad\qquad
 \begin{array}{c|cc}
 \cdot & 0 & 1\\\hline
 0 & 0 & 0\\
 1 & 0 & 1
 \end{array}
\end{equation*}
The surprising entry is $1+1=0$. It simply says that odd plus odd is even. We write $\F_2$ for the set $\{0,1\}$ with these two operations. In $\F_2$ we can add, subtract and multiply, and we can also divide by every element except $0$. A set of numbers with these properties is called a \emph{field}, and $\F_2$ is the smallest field there is.

The same idea works with other remainders. Sorting the integers by their remainder after division by $3$ gives three classes, which we write $0$, $1$ and $2$. They are added and multiplied by adding and multiplying the remainders and then taking the remainder again. For example, $2+2=1$ and $2\cdot2=1$, because $4$ leaves remainder $1$ after division by $3$. The last equation says that dividing by $2$ is the same as multiplying by $2$, and one can check that every nonzero class has such a partner. So the three classes form a field, which we write $\F_3$.

Remainders after division by $4$ behave differently. There $2\cdot2=0$, and multiplying $2$ by $0$, $1$, $2$ and $3$ gives only $0$ and $2$. No class times $2$ gives $1$, so we cannot divide by $2$. In general, the remainders after division by $n$ form a field exactly when $n$ is a prime number $p$, and this field is written $\F_p$. There are also fields with $4$, $8$ or $9$ elements, but they are not built from remainders of integers. A field with $q$ elements exists exactly when $q$ is a power of a prime, and we will not need the ones with $q$ not prime for some time.

We can now form polynomials whose coefficients lie in $\F_2$, such as $x^2+x+1$ or $x^5+x^2$. They are added and multiplied as usual, except that the coefficients follow the tables above. For example,
\begin{equation*}
 (x+1)^2=x^2+2x+1=x^2+1,
\end{equation*}
because $2=1+1=0$ in $\F_2$. We write $\F_2[x]$ for the set of all these polynomials. Division with remainder works in $\F_2[x]$ exactly as before, so $\F_2[x]$ is a new place where the arithmetic of the integers can be imitated, but with polynomials.

\section{Primes}

A positive integer greater than $1$ is prime if it cannot be written as a product of two smaller positive integers. The first primes are $2,3,5,7,11$. Every positive integer greater than $1$ is a product of primes in exactly one way, up to the order of the factors. For example, $60=2\cdot2\cdot3\cdot5$.

In $\F_2[x]$, the role of the primes is played by the polynomials that cannot be written as a product of two polynomials of smaller degree. They are called \emph{irreducible}. The two polynomials $x$ and $x+1$ of degree $1$ are irreducible, because a polynomial of degree $1$ cannot be split into pieces of smaller degree. Among the four polynomials of degree $2$ with leading coefficient $1$, three are products of polynomials of degree $1$:
\begin{equation*}
 x^2=x\cdot x,\qquad x^2+x=x\cdot(x+1),\qquad x^2+1=(x+1)\cdot(x+1).
\end{equation*}
The fourth one, $x^2+x+1$, is irreducible. If it were a product of two polynomials of degree $1$, then one of them would be $x$ or $x+1$, and $x^2+x+1$ would vanish at $x=0$ or at $x=1$. But substituting gives $0+0+1=1$ and $1+1+1=1$, so it vanishes at neither.

Every polynomial in $\F_2[x]$ of positive degree is a product of irreducible polynomials in exactly one way, up to the order of the factors. The proof is the same as the proof for integers, because it uses only division with remainder.

\section{Size}

For a nonzero integer $n$, the absolute value $|n|$ measures its size. It has two familiar properties:
\begin{equation*}
 |mn|=|m|\,|n|,\qquad |m+n|\leq|m|+|n|.
\end{equation*}
For a nonzero polynomial $f$ in $\F_2[x]$ we define its size to be
\begin{equation*}
 |f|=2^{\deg f},
\end{equation*}
and we set $|0|=0$. This choice makes the two worlds look alike when we count. There are $2^d$ polynomials of degree less than $d$ in $\F_2[x]$, because each of the $d$ coefficients of $1,x,\ldots,x^{d-1}$ is either $0$ or $1$. So there are exactly $N$ polynomials of size less than $N=2^d$, just as there are $N$ nonnegative integers less than $N$.

For $d=3$ the eight polynomials of degree less than $3$ are listed below. Reading the coefficients of $x^2$, $x$ and $1$ as the digits of a number written in base $2$ matches each polynomial with one of the integers $0,1,\ldots,7$.
\begin{center}
\begin{tabular}{lcccccccc}
\toprule
polynomial & $0$ & $1$ & $x$ & $x+1$ & $x^2$ & $x^2+1$ & $x^2+x$ & $x^2+x+1$\\
coefficients & $000$ & $001$ & $010$ & $011$ & $100$ & $101$ & $110$ & $111$\\
integer & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
size & $0$ & $1$ & $2$ & $2$ & $4$ & $4$ & $4$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
The size of a polynomial is the largest power of $2$ that is at most the matching integer. So the size measures roughly how large the matching integer is, but not exactly. The integers $4$ and $7$ are different, while $x^2$ and $x^2+x+1$ have the same size $4$.

The matching does not respect addition. In base $2$ we have $011+001=100$, which says $3+1=4$, because the two ones in the last digit produce a carry. For polynomials, $(x+1)+1=x$, because $1+1=0$ in $\F_2$ and nothing is carried. Polynomials over $\F_2$ are added like numbers in base $2$ in which every carry is thrown away.

The degree of a product is the sum of the degrees, so $|fg|=|f|\,|g|$, as for integers. Sums are where the two worlds first differ. Adding two polynomials never raises the degree, so
\begin{equation*}
 |f+g|\leq\max\bigl(|f|,|g|\bigr).
\end{equation*}
This is much stronger than the inequality for integers. For integers, $1+1=2$ is larger than both summands. For polynomials, a sum is never larger than the larger summand, and in $\F_2[x]$ we even have $f+f=0$ for every $f$. This difference will shape everything that follows.

\section{The table so far}

We can collect what we have seen in two columns. The left column is the arithmetic of the integers. The right column is its twin in $\F_2[x]$.
\begin{twintable}{Integers}{Polynomials over $\F_2$}
$\Z=\{\ldots,-1,0,1,\ldots\}$ & $\F_2[x]$\\
division with remainder & division with remainder\\
primes $2,3,5,\ldots$ & irreducible polynomials $x,\ x+1,\ x^2+x+1,\ldots$\\
unique factorization & unique factorization\\
size $|n|$ & size $|f|=2^{\deg f}$\\
$|m+n|\leq|m|+|n|$ & $|f+g|\leq\max(|f|,|g|)$\\
\end{twintable}
The rest of these notes extends this table. The numbers $e$ and $\pi$ belong to the left column, and in the coming chapters we construct their twins in the right column.

%% file: chapters/02-precisely.tex
\chapter{Numbers and polynomials, precisely}\label{ch:precisely}

In the first chapter we compared integers and polynomials through examples. To go further we have to keep track of many objects at once, and for this bookkeeping we use the standard notation of mathematics. This chapter introduces that notation a little at a time, together with precise definitions of the objects from the first chapter. Along the way it shows what a definition, a theorem and a proof look like.

\section{Sets}

A \emph{set} is a collection of objects, which are called its \emph{elements}. A set can be described by listing its elements between curly brackets. For example, $\{0,1\}$ is the set whose elements are $0$ and $1$. We write $a\in S$ to say that $a$ is an element of the set $S$, and $a\notin S$ to say that it is not. So $1\in\{0,1\}$ and $2\notin\{0,1\}$.

Some sets of numbers are used so often that they have their own names. We write
\begin{align*}
 \N&=\{0,1,2,3,\ldots\}&&\text{for the natural numbers},\\
 \Z&=\{\ldots,-2,-1,0,1,2,\ldots\}&&\text{for the integers},\\
 \Q&&&\text{for the fractions, also called the rational numbers},\\
 \R&&&\text{for the real numbers, the points of the number line}.
\end{align*}
Some books do not count $0$ as a natural number, and we will say so whenever this matters. The letter $\Z$ comes from the German word \emph{Zahlen}, which means numbers, and $\Q$ comes from \emph{quotient}.

A set $S$ is a \emph{subset} of a set $T$ if every element of $S$ is also an element of $T$. We then write $S\subseteq T$. For example,
\begin{equation*}
 \N\subseteq\Z\subseteq\Q\subseteq\R.
\end{equation*}
A set can also be described by a property of its elements. The set of even integers is
\begin{equation*}
 \{n\in\Z: n\text{ is even}\}=\{\ldots,-4,-2,0,2,4,\ldots\}.
\end{equation*}
The expression on the left is read ``the set of integers $n$ such that $n$ is even''. The colon stands for ``such that''.

\section{Definitions, theorems and proofs}

Mathematical texts are built from a few kinds of statements, and each kind has a label. A \emph{definition} fixes the meaning of a word or a symbol. After a word has been defined, it means exactly what the definition says, even if it has a different meaning in everyday language. A \emph{theorem} is a statement that has been shown to be true. The argument that shows it is the \emph{proof}, and it may use only definitions and statements proved earlier. A small theorem that is mainly a step towards a larger one is often called a \emph{lemma}, and a statement that follows quickly from a theorem is called a \emph{corollary}. The end of a proof is marked with a small square.

We have already seen two theorems, although we did not call them that. Every integer greater than $1$ is a product of primes in exactly one way, and the same is true for polynomials over $\F_2$. In this chapter we prove the theorem on which both of these rest, division with remainder. Deducing unique factorization from it takes a few more steps, which can be found in any textbook on algebra, and we use unique factorization without proof.

\section{Fields}

The first chapter called $\F_2$ a field because we can add, subtract, multiply and divide in it. We now say precisely what this means. An \emph{operation} on a set $K$ is a rule that takes two elements of $K$ and produces an element of $K$. Addition and multiplication of integers are operations on $\Z$.

\begin{definition}\label{def:field}
A \emph{field} is a set $K$ together with two operations, written $a+b$ and $a\cdot b$ or simply $ab$, that satisfy the following rules for all $a,b,c\in K$.
\begin{enumerate}
\item The order does not matter: $a+b=b+a$ and $ab=ba$.
\item Brackets do not matter: $(a+b)+c=a+(b+c)$ and $(ab)c=a(bc)$.
\item Multiplication distributes over addition: $a(b+c)=ab+ac$.
\item There are two different elements $0$ and $1$ in $K$ such that $a+0=a$ and $a\cdot1=a$.
\item There is an element $-a$ in $K$ such that $a+(-a)=0$.
\item If $a\neq0$, there is an element $a^{-1}$ in $K$ such that $a\cdot a^{-1}=1$.
\end{enumerate}
\end{definition}

These are the rules of arithmetic that everyone uses without thinking about them. Rule 5 makes subtraction possible, since we can define $a-b=a+(-b)$. Rule 6 makes division possible, since for $b\neq0$ we can define $a/b=a\cdot b^{-1}$. The numbers $\Q$ and $\R$ form fields.

\begin{example}
The integers $\Z$ do not form a field. Rules 1 to 5 hold, but rule 6 fails for $a=2$, because there is no integer $b$ with $2b=1$. This is the sense in which division ``escapes'' the integers.
\end{example}

One consequence of the rules will be used again and again. In a field, a product of two nonzero elements is never zero.

\begin{lemma}\label{lem:no-zero-divisors}
Let $K$ be a field and let $a,b\in K$. If $ab=0$, then $a=0$ or $b=0$.
\end{lemma}

\begin{proof}
Suppose that $ab=0$ and $a\neq0$. We show that $b=0$. By rule 6 there is an element $a^{-1}$, and multiplying both sides of $ab=0$ by it gives $a^{-1}ab=a^{-1}\cdot0$. The left side equals $1\cdot b=b$. The right side equals $0$, because $x\cdot 0=0$ for every $x$ in a field. (This last fact also follows from the rules: $x\cdot0=x\cdot(0+0)=x\cdot0+x\cdot0$, and adding $-(x\cdot0)$ to both sides gives $0=x\cdot0$.) Hence $b=0$.
\end{proof}

Now we can describe the fields from the first chapter precisely. Let $n\geq2$ be an integer. We write $\Z/n\Z$ for the set $\{0,1,\ldots,n-1\}$ of possible remainders after division by $n$. Two elements of $\Z/n\Z$ are added by adding them as integers and taking the remainder after division by $n$, and they are multiplied in the same way. In $\Z/5\Z$, for example, $3+4=2$ and $3\cdot4=2$, because $7$ and $12$ both leave remainder $2$ after division by $5$. Rules 1 to 5 hold in $\Z/n\Z$ because they hold for the integers. The question is rule 6.

\begin{theorem}\label{thm:Fp}
Let $n\geq2$ be an integer. Then $\Z/n\Z$ is a field if and only if $n$ is a prime number.
\end{theorem}

The phrase ``if and only if'' means that the two statements are either both true or both false. So the theorem makes two claims. If $n$ is prime, then $\Z/n\Z$ is a field. If $n$ is not prime, then it is not.

\begin{proof}
Suppose first that $n$ is not prime. Then $n=ab$ for integers $a$ and $b$ with $1<a<n$ and $1<b<n$. As elements of $\Z/n\Z$, both $a$ and $b$ are nonzero, but $ab=0$, because $ab=n$ leaves remainder $0$. By Lemma~\ref{lem:no-zero-divisors}, this cannot happen in a field. So $\Z/n\Z$ is not a field.

Now suppose that $n=p$ is prime, and let $a$ be a nonzero element of $\Z/p\Z$. We must find an element $b$ with $ab=1$. Consider the $p$ products
\begin{equation*}
 a\cdot0,\ a\cdot1,\ a\cdot2,\ \ldots,\ a\cdot(p-1)
\end{equation*}
in $\Z/p\Z$. We claim that they are all different. If $a\cdot b=a\cdot c$ with $0\leq c<b\leq p-1$, then the integer $a(b-c)$ is divisible by $p$. Since $p$ is prime, unique factorization shows that $p$ divides $a$ or $b-c$. But both $a$ and $b-c$ lie between $1$ and $p-1$, so neither is divisible by $p$. This proves the claim. So the products are $p$ different elements of a set with $p$ elements, and therefore every element of $\Z/p\Z$ appears among them. In particular one of them equals $1$.
\end{proof}

For a prime $p$ we write $\F_p$ for the field $\Z/p\Z$. As we mentioned in the first chapter, there are also fields with $4$, $8$ or $9$ elements, which are built differently. We construct them in Section~\ref{sec:finite-fields}. A field with $q$ elements exists exactly when $q$ is a power of a prime, and all fields with $q$ elements have the same arithmetic, up to renaming the elements. From now on the letter $q$ always stands for a power of a prime, and $\F_q$ for a field with $q$ elements. A reader who prefers to may take $q$ to be a prime throughout.

\section{Positive characteristic}

In $\F_2$ we have $1+1=0$, and in $\F_3$ we have $1+1+1=0$. In $\Q$ and in $\R$, adding $1$ to itself never gives $0$. This difference has a name.

\begin{definition}
The \emph{characteristic} of a field $K$ is the smallest positive integer $n$ such that adding $1$ to itself $n$ times gives $0$. If there is no such $n$, the characteristic of $K$ is $0$.
\end{definition}

The fields $\Q$ and $\R$ have characteristic $0$, and $\F_p$ has characteristic $p$. The characteristic of a field, when it is positive, is always a prime number, and the characteristic of $\F_q$ is the prime $p$ of which $q$ is a power. The title of these notes refers to fields of positive characteristic, such as $\F_q$ and the fields built from it in the coming sections.

Arithmetic in positive characteristic has a feature with no counterpart for ordinary numbers. In the first chapter we computed $(x+1)^2=x^2+1$ over $\F_2$. The general version of this computation is the following.

\begin{theorem}\label{thm:frobenius}
Let $K$ be a field of characteristic $p>0$ and let $a,b\in K$. Then
\begin{equation*}
 (a+b)^p=a^p+b^p.
\end{equation*}
\end{theorem}

\begin{proof}
By the binomial theorem,
\begin{equation*}
 (a+b)^p=\sum_{k=0}^{p}\binom pk a^kb^{p-k}=a^p+b^p+\sum_{k=1}^{p-1}\binom pk a^kb^{p-k},
\end{equation*}
where the symbol $\sum$ denotes a sum over the indicated range of $k$. We show that every binomial coefficient $\binom pk$ with $1\leq k\leq p-1$ is divisible by $p$. Then each term of the last sum is a multiple of $p\cdot1=0$, and the theorem follows. We have
\begin{equation*}
 \binom pk=\frac{p!}{k!\,(p-k)!},
\end{equation*}
where $m!=1\cdot2\cdots m$. The prime $p$ divides the numerator $p!$. The denominator is a product of integers between $1$ and $p-1$, none of which is divisible by $p$, so by unique factorization the denominator is not divisible by $p$. Since $\binom pk$ is an integer, the factor $p$ of the numerator survives in it.
\end{proof}

Applying the theorem repeatedly gives $(a+b)^{p^m}=a^{p^m}+b^{p^m}$ for every $m\geq1$, and in particular $(a+b)^q=a^q+b^q$ in a field of characteristic $p$. Raising to the power $q$ therefore behaves well with addition, something that squaring never does for ordinary numbers. The map $x\mapsto x^q$ is called the \emph{Frobenius map}. This simple fact will be behind many of the constructions in these notes.

\section{Polynomials}

From now on we write the variable of our polynomials as $\theta$, the Greek letter theta, instead of $x$. This is the letter used in the research papers that these notes lead to.

\begin{definition}
Let $K$ be a field. A \emph{polynomial} in $\theta$ with coefficients in $K$ is an expression
\begin{equation*}
 f=a_0+a_1\theta+a_2\theta^2+\cdots+a_n\theta^n
\end{equation*}
with $n\in\N$ and $a_0,\ldots,a_n\in K$. Two polynomials are equal if all their coefficients are equal, where missing coefficients count as $0$. We write $K[\theta]$ for the set of all polynomials in $\theta$ with coefficients in $K$.
\end{definition}

Polynomials are added and multiplied in the usual way, using the operations of $K$ for the coefficients. A polynomial is an expression and not a function. The difference matters over finite fields. The polynomial $\theta^2+\theta$ in $\F_2[\theta]$ is not the zero polynomial, because its coefficients are not all $0$. But substituting either element of $\F_2$ gives $0$, since $0^2+0=0$ and $1^2+1=0$.

If $f\neq0$, the largest $n$ with $a_n\neq0$ is the \emph{degree} of $f$, written $\deg f$, and $a_n$ is its \emph{leading coefficient}. A polynomial with leading coefficient $1$ is called \emph{monic}. The zero polynomial has no largest nonzero coefficient, and it is convenient to give it the degree $-\infty$, a symbol that we treat as smaller than every integer and that stays $-\infty$ when an integer is added to it.

\begin{lemma}\label{lem:degree}
Let $K$ be a field and let $f,g\in K[\theta]$. Then
\begin{equation*}
 \deg(fg)=\deg f+\deg g\qquad\text{and}\qquad\deg(f+g)\leq\max(\deg f,\deg g).
\end{equation*}
\end{lemma}

\begin{proof}
If $f$ or $g$ is zero, both statements are clear from the convention on $-\infty$. Otherwise, let $f$ have degree $n$ and leading coefficient $a$, and let $g$ have degree $m$ and leading coefficient $b$. When we multiply out $fg$, the highest power of $\theta$ that occurs is $\theta^{n+m}$, and its coefficient is $ab$. This coefficient is nonzero by Lemma~\ref{lem:no-zero-divisors}, so $\deg(fg)=n+m$. For the sum, no power of $\theta$ higher than both $n$ and $m$ appears in $f+g$.
\end{proof}

\section{Division with remainder}

We can now prove the theorem that the whole analogy rests on. For the integers it says that dividing $a$ by $b\neq0$ leaves a remainder smaller than $|b|$. For polynomials it reads as follows.

\begin{theorem}[Division with remainder]\label{thm:division}
Let $K$ be a field and let $f,g\in K[\theta]$ with $g\neq0$. Then there are polynomials $h$ and $r$ in $K[\theta]$ such that
\begin{equation*}
 f=hg+r\qquad\text{and}\qquad\deg r<\deg g.
\end{equation*}
Moreover, $h$ and $r$ are unique.
\end{theorem}

The polynomial $h$ is the \emph{quotient} and $r$ is the \emph{remainder}. The word ``unique'' means that there is only one pair $h,r$ with these two properties.

\begin{proof}
Let $m$ be the degree of $g$ and $b$ its leading coefficient. We first show that $h$ and $r$ exist. If $\deg f<m$, we can take $h=0$ and $r=f$. Otherwise, let $f$ have degree $n\geq m$ and leading coefficient $a$, and consider
\begin{equation*}
 f_1=f-\frac ab\,\theta^{n-m}g.
\end{equation*}
The polynomial we subtract has degree $n$ and leading coefficient $a$, so the terms with $\theta^n$ cancel and $\deg f_1<\deg f$. If $\deg f_1\geq m$, we repeat the step with $f_1$ in place of $f$, and so on. The degree drops with every step, so after finitely many steps we reach a polynomial of degree less than $m$. This polynomial is $f$ minus a multiple of $g$, say $f-hg$, and we take it as $r$.

Now suppose that $f=hg+r=h'g+r'$, where $r$ and $r'$ both have degree less than $m$. Then
\begin{equation*}
 (h-h')g=r'-r.
\end{equation*}
By Lemma~\ref{lem:degree}, the right side has degree less than $m$. If $h\neq h'$, the left side has degree $\deg(h-h')+m\geq m$, which is impossible. So $h=h'$, and then $r=r'$.
\end{proof}

The existence part of the proof is the long division of polynomials taught in school. It needs the division $a/b$ of coefficients, and this is where we use that $K$ is a field. With integer coefficients the process can get stuck. For instance, $\theta^2$ cannot be divided by $2\theta$ with a remainder of degree $0$ if all coefficients have to be integers.

\begin{example}
In $\F_3[\theta]$, let us divide $f=\theta^3+\theta+2$ by $g=2\theta^2+1$. The leading coefficients are $a=1$ and $b=2$, and in $\F_3$ we have $1/2=2$, because $2\cdot2=1$. So the first step subtracts $2\theta\cdot g=4\theta^3+2\theta=\theta^3+2\theta$, which gives
\begin{equation*}
 f_1=(\theta^3+\theta+2)-(\theta^3+2\theta)=-\theta+2=2\theta+2.
\end{equation*}
This has degree $1<2$, so we stop. The result is
\begin{equation*}
 \theta^3+\theta+2=2\theta\cdot(2\theta^2+1)+(2\theta+2).
\end{equation*}
Multiplying out the right side gives $\theta^3+2\theta+2\theta+2=\theta^3+4\theta+2=\theta^3+\theta+2$, as it should.
\end{example}

\section{Finite fields from polynomials, and QR codes}\label{sec:finite-fields}

We can now build the fields with $4$, $8$ or $9$ elements, and see how they are used in everyday technology. The construction imitates Theorem~\ref{thm:Fp}, with polynomials in place of integers and an irreducible polynomial in place of a prime. Since the polynomials here play a different role from those in $\theta$, we write their variable as $x$ in this section.

Let $f\in\F_p[x]$ be an irreducible polynomial of degree $d$. By Theorem~\ref{thm:division}, every polynomial leaves a remainder of degree less than $d$ after division by $f$. There are $p^d$ such remainders, because each of the $d$ coefficients of $1,x,\ldots,x^{d-1}$ can take $p$ values. We add and multiply remainders as polynomials and then take the remainder after division by $f$ again, exactly as for $\Z/n\Z$.

\begin{theorem}\label{thm:finite-fields}
The remainders after division by an irreducible polynomial $f\in\F_p[x]$ of degree $d$ form a field with $p^d$ elements.
\end{theorem}

\begin{proof}
Rules 1 to 5 of Definition~\ref{def:field} hold because they hold for polynomials. For rule 6, let $a$ be a nonzero remainder, and consider the $p^d$ products $a\cdot b$, where $b$ runs over all remainders. If $a\cdot b=a\cdot c$ for two different remainders $b$ and $c$, then $f$ divides $a(b-c)$. Since $f$ is irreducible, unique factorization shows that $f$ divides $a$ or $b-c$. Both have degree less than $d$ and are not zero, so neither is divisible by $f$. Hence the $p^d$ products are all different, so every remainder appears among them, and in particular one of them equals $1$.
\end{proof}

\begin{example}
Take $p=2$ and the irreducible polynomial $f=x^2+x+1$ of the first chapter. The four remainders are $0$, $1$, $x$ and $x+1$, and we write $\alpha$ for the remainder $x$. Since $x^2=(x^2+x+1)+(x+1)$ in $\F_2[x]$, we have $\alpha^2=\alpha+1$. With this rule the multiplication table is
\begin{equation*}
 \begin{array}{c|cccc}
 \cdot & 0 & 1 & \alpha & \alpha+1\\\hline
 0 & 0 & 0 & 0 & 0\\
 1 & 0 & 1 & \alpha & \alpha+1\\
 \alpha & 0 & \alpha & \alpha+1 & 1\\
 \alpha+1 & 0 & \alpha+1 & 1 & \alpha
 \end{array}
\end{equation*}
For example, $\alpha(\alpha+1)=\alpha^2+\alpha=2\alpha+1=1$. Every nonzero element has an inverse, and we have built the field $\F_4$ with four elements. Its elements are also the powers $\alpha^0=1$, $\alpha^1=\alpha$ and $\alpha^2=\alpha+1$, together with $0$.
\end{example}

The same construction with the polynomial
\begin{equation*}
 x^8+x^4+x^3+x^2+1,
\end{equation*}
which is irreducible over $\F_2$, gives a field with $2^8=256$ elements. Each element is a remainder of degree less than $8$, so it is described by its $8$ coefficients, each $0$ or $1$. These are the $8$ bits of one byte, and so the field $\F_{256}$ is a way of doing arithmetic with bytes. In it, the remainder $\alpha=x$ has the property that its powers $\alpha^0,\alpha^1,\ldots,\alpha^{254}$ are exactly the $255$ nonzero elements.

QR codes use this field to survive damage, through a method found by Reed and Solomon in 1960 \cite{reedsolomon1960}. We explain it with $\F_4$ in place of $\F_{256}$, and with polynomials in a new variable $y$ whose coefficients lie in $\F_4$. Suppose we want to send the two symbols $\alpha$ and $1$. We write them as the coefficients of $m(y)=y+\alpha$. Both sender and receiver agree on the polynomial
\begin{equation*}
 g(y)=(y-1)(y-\alpha)=y^2+(\alpha+1)y+\alpha,
\end{equation*}
whose roots are $1$ and $\alpha$. The sender divides $y^2m(y)=y^3+\alpha y^2$ by $g(y)$ with remainder, which gives
\begin{equation*}
 y^3+\alpha y^2=(y+1)\,g(y)+(y+\alpha).
\end{equation*}
The sender then transmits the four coefficients of
\begin{equation*}
 c(y)=y^3+\alpha y^2+y+\alpha,
\end{equation*}
which is $y^2m(y)$ minus the remainder, written with plus signs because $-1=1$ in characteristic $2$. By construction $c(y)$ is a multiple of $g(y)$, so $c(1)=0$ and $c(\alpha)=0$. Indeed $c(1)=1+\alpha+1+\alpha=0$, and $c(\alpha)=\alpha^3+\alpha^3+\alpha+\alpha=0$, using $\alpha^3=1$.

The receiver substitutes $1$ and $\alpha$ into what arrives. If one symbol was damaged in transit, say the last coefficient $\alpha$ arrived as $0$, the received polynomial $y^3+\alpha y^2+y$ gives the value $\alpha$ at $y=1$ instead of $0$, and the damage is detected. With more roots in $g$ one can do better. If $g$ has $2t$ roots $1,\alpha,\ldots,\alpha^{2t-1}$, and the number of transmitted symbols is less than the size of the field, then the values of the received polynomial at these roots determine where up to $t$ damaged symbols are and what they should have been. A QR code uses this method over $\F_{256}$, with one byte per symbol and with the field and the polynomials fixed by its international standard \cite{iso18004}. Depending on how many check symbols it carries, it can repair about $7\%$, $15\%$, $25\%$ or $30\%$ of its bytes. This is why a QR code can still be read when part of it is dirty, torn or covered by a logo. Figure~\ref{fig:qr} shows an example.

\begin{figure}[ht]
\centering
\includegraphics{figures/qr.pdf}
\caption{A QR code with the highest level of error correction, which encodes the sentence ``e\_C(1) and the Carlitz period are algebraically independent''. On the right, about an eighth of the code is covered. A QR reader still recovers the full sentence from both versions, because the Reed-Solomon check bytes restore the missing part.}\label{fig:qr}
\end{figure}

\section{Fractions}

Division escapes the integers, and the fractions are what we get when we stop it from escaping. A fraction is written $a/b$ with $a,b\in\Z$ and $b\neq0$, and two fractions $a/b$ and $c/d$ are equal when $ad=bc$. So $2/4=1/2$, because $2\cdot2=4\cdot1$. Fractions are added and multiplied by the rules
\begin{equation*}
 \frac ab+\frac cd=\frac{ad+bc}{bd},\qquad\frac ab\cdot\frac cd=\frac{ac}{bd},
\end{equation*}
and with these operations $\Q$ is a field. The inverse of a nonzero fraction $a/b$ is $b/a$.

Exactly the same construction works for polynomials. Let $K$ be a field. A \emph{rational function} in $\theta$ over $K$ is an expression $f/g$ with $f,g\in K[\theta]$ and $g\neq0$. Two rational functions $f/g$ and $f'/g'$ are equal when $fg'=f'g$, and they are added and multiplied by the same rules as fractions. We write $K(\theta)$ for the set of rational functions, with round brackets in place of the square brackets of $K[\theta]$. It is a field, and it contains $K[\theta]$, because a polynomial $f$ is the rational function $f/1$.

\begin{example}
In $\F_2(\theta)$ we have
\begin{equation*}
 \frac{\theta^2+1}{\theta+1}=\theta+1,
\end{equation*}
because $\theta^2+1=(\theta+1)^2$ in characteristic $2$. Adding two rational functions gives
\begin{equation*}
 \frac1\theta+\frac1{\theta+1}=\frac{(\theta+1)+\theta}{\theta(\theta+1)}=\frac1{\theta^2+\theta},
\end{equation*}
because $\theta+\theta=2\theta=0$.
\end{example}

The field $\F_q(\theta)$ is the twin of $\Q$. In research papers it is often denoted by the letter $k$.

\section{Size, precisely}

In the first chapter we measured the size of a polynomial over $\F_2$ by $2^{\deg f}$. Over $\F_q$ the natural choice is $q^{\deg f}$, because there are exactly $q^d$ polynomials of degree less than $d$. We extend it to rational functions.

\begin{definition}
The \emph{size} of a nonzero rational function $f/g$ in $\F_q(\theta)$ is
\begin{equation*}
 \Bigl|\frac fg\Bigr|=q^{\deg f-\deg g},
\end{equation*}
and the size of $0$ is $|0|=0$.
\end{definition}

The same rational function can be written in many ways, for example $1/\theta=\theta/\theta^2$, so we must check that the size does not depend on how we write it. If $f/g=f'/g'$, then $fg'=f'g$, and Lemma~\ref{lem:degree} gives $\deg f+\deg g'=\deg f'+\deg g$. Hence $\deg f-\deg g=\deg f'-\deg g'$, and the two ways of writing give the same size.

\begin{theorem}\label{thm:size}
For all $a,b\in\F_q(\theta)$,
\begin{equation*}
 |ab|=|a|\,|b|\qquad\text{and}\qquad|a+b|\leq\max\bigl(|a|,|b|\bigr).
\end{equation*}
\end{theorem}

\begin{proof}
Both statements are clear if $a$ or $b$ is zero, so let both be nonzero. The first statement follows from Lemma~\ref{lem:degree}, because degrees add when we multiply numerators and when we multiply denominators. For the second, we write $a$ and $b$ with a common denominator, as $a=f/h$ and $b=g/h$. Then $a+b=(f+g)/h$, and Lemma~\ref{lem:degree} gives
\begin{equation*}
 |a+b|=q^{\deg(f+g)-\deg h}\leq q^{\max(\deg f,\deg g)-\deg h}=\max\bigl(|a|,|b|\bigr).\qedhere
\end{equation*}
\end{proof}

When the two sizes are different, the inequality becomes an equality. This fact will be used constantly.

\begin{corollary}\label{cor:strict}
Let $a,b\in\F_q(\theta)$ with $|a|\neq|b|$. Then $|a+b|=\max\bigl(|a|,|b|\bigr)$.
\end{corollary}

\begin{proof}
We may assume that $|a|>|b|$, since otherwise we exchange the names of $a$ and $b$. Theorem~\ref{thm:size} gives $|a+b|\leq|a|$, so we must show that $|a+b|\geq|a|$. The constant $-1$ is a polynomial of degree $0$, so $|-1|=1$ and $|-b|=|b|$. Now we write $a=(a+b)+(-b)$ and apply Theorem~\ref{thm:size} again, which gives
\begin{equation*}
 |a|\leq\max\bigl(|a+b|,|b|\bigr).
\end{equation*}
The maximum cannot be $|b|$, because $|b|<|a|$. So it is $|a+b|$, and $|a|\leq|a+b|$.
\end{proof}

Nothing like this holds for ordinary numbers. In $\Q$ we have $|3|\neq|-2|$, but $|3+(-2)|=1$ is smaller than both.

Sizes can now be smaller than $1$. The rational function $1/\theta$ has size $q^{-1}=1/q$, and in general $|1/\theta^n|=q^{-n}$. So the rational functions
\begin{equation*}
 \frac1\theta,\ \frac1{\theta^2},\ \frac1{\theta^3},\ \ldots
\end{equation*}
become smaller and smaller, in the same way as the fractions $1/10$, $1/100$, $1/1000$, and so on. The decimal expansion of a real number is built from such powers of $1/10$. Building the same kind of expansion from powers of $1/\theta$ is the subject of the next chapter.

\section{The table so far}

We can now rewrite the table of the first chapter for a general field $\F_q$ and add the new rows.
\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a/b|$ & size $|f/g|=q^{\deg f-\deg g}$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
\end{twintable}

%% file: chapters/03-expansions.tex
\chapter{Expansions and limits}\label{ch:expansions}

The second chapter ended with the rational functions $1/\theta$, $1/\theta^2$, $1/\theta^3,\ldots$, which become smaller and smaller in the same way as the fractions $1/10$, $1/100$, $1/1000,\ldots$. Powers of $1/10$ are the building blocks of decimal expansions, and decimal expansions describe the real numbers. In this chapter we build the same kind of expansions from powers of $1/\theta$. They give the twin of the real numbers, and this twin turns out to be simpler than the original in several ways.

\section{Why fractions are not enough}

Some lengths that occur naturally are not fractions. The diagonal of a square with side $1$ has length $\sqrt2$, by the theorem of Pythagoras, and $\sqrt2$ is not a fraction.

\begin{theorem}\label{thm:sqrt2}
There is no fraction $x\in\Q$ with $x^2=2$.
\end{theorem}

\begin{proof}
Suppose that $x^2=2$ for some fraction $x$. We may take $x$ positive and write $x=a/b$ with positive integers $a$ and $b$. Then $a^2=2b^2$. Now we count how many times the prime $2$ occurs in the factorization of each side into primes. If $2$ occurs $m$ times in $a$, it occurs $2m$ times in $a^2$, which is an even number of times. In the same way it occurs an even number of times in $b^2$, and therefore an odd number of times in $2b^2$. By unique factorization the two sides cannot be equal, which is a contradiction.
\end{proof}

Even though $\sqrt2$ is not a fraction, there are fractions as close to it as we like. The decimals
\begin{equation*}
 1,\quad 1.4,\quad 1.41,\quad 1.414,\quad 1.4142,\quad\ldots
\end{equation*}
are fractions, for example $1.41=141/100$, and their squares $1$, $1.96$, $1.9881$, $1.999396$, $1.99996164$ come closer and closer to $2$. The real numbers are what we get when we add to $\Q$ all the numbers that such sequences of fractions approach. Concretely, a real number is given by a decimal expansion with infinitely many digits after the decimal point, such as $\sqrt2=1.41421356\ldots$ or $\pi=3.14159265\ldots$. Filling the gaps of a field in this way is called \emph{completing} it, and $\R$ is the completion of $\Q$.

There is a small nuisance in this description. Two different decimal expansions can describe the same real number, for example $0.999\ldots=1$. We will see that the twin of $\R$ does not have this problem.

\section{Limits}

The phrase ``closer and closer'' has a precise meaning, which we now give. A \emph{sequence} is an infinite list $x_1,x_2,x_3,\ldots$, and we write it as $(x_n)$. The definition uses only a notion of size, so it works in every field that has one. For now these are $\Q$ and $\R$ with the absolute value, and $\F_q(\theta)$ with the size of the second chapter.

\begin{definition}\label{def:limit}
A sequence $(x_n)$ \emph{converges} to $x$ if for every positive real number $\varepsilon$ there is an integer $N$ such that
\begin{equation*}
 |x_n-x|<\varepsilon\qquad\text{for all }n\geq N.
\end{equation*}
In this case $x$ is called the \emph{limit} of the sequence. A sequence that does not converge to any $x$ is said to \emph{diverge}.
\end{definition}

The Greek letter $\varepsilon$ (epsilon) stands for a tolerance. The definition says that however small a tolerance we choose, the sequence eventually comes within that tolerance of $x$ and stays there. For example, the sequence $1,\,1.4,\,1.41,\ldots$ above converges to $\sqrt2$ in $\R$, because its $n$-th term agrees with $\sqrt2$ in the first $n-1$ digits after the decimal point, so it differs from $\sqrt2$ by less than $10^{-(n-1)}$.

An infinite sum $a_1+a_2+a_3+\cdots$ is called a \emph{series}. Its value is defined as a limit. We form the \emph{partial sums}
\begin{equation*}
 s_n=a_1+a_2+\cdots+a_n,
\end{equation*}
and if the sequence $(s_n)$ converges to $s$, we say that the series converges and write $a_1+a_2+\cdots=s$. For example,
\begin{equation*}
 \frac12+\frac14+\frac18+\cdots=1,
\end{equation*}
because the $n$-th partial sum is $1-1/2^n$, which differs from $1$ by $1/2^n$.

For a series to converge, its terms must become small. In $\R$ this is not enough, as the following classical example shows.

\begin{theorem}\label{thm:harmonic}
The series $1+\frac12+\frac13+\frac14+\cdots$ diverges in $\R$, although its terms converge to $0$.
\end{theorem}

\begin{proof}
We group the terms in blocks whose lengths double:
\begin{equation*}
 1+\frac12+\Bigl(\frac13+\frac14\Bigr)+\Bigl(\frac15+\frac16+\frac17+\frac18\Bigr)+\Bigl(\frac19+\cdots+\frac1{16}\Bigr)+\cdots.
\end{equation*}
The block from $\frac1{2^m+1}$ to $\frac1{2^{m+1}}$ has $2^m$ terms, each at least $\frac1{2^{m+1}}$, so the block adds at least $\frac12$. Hence the partial sums grow beyond every bound, and they cannot converge to any real number.
\end{proof}

\section{Expansions in powers of \texorpdfstring{$1/\theta$}{1/theta}}

We now build the twin of decimal expansions. In place of the digits $0,\ldots,9$ we use the elements of $\F_q$, and in place of the powers of $10$ we use the powers of $\theta$.

\begin{definition}
A \emph{Laurent series} in $1/\theta$ over $\F_q$ is an expression
\begin{equation*}
 x=\sum_{n\leq N}a_n\theta^n=a_N\theta^N+a_{N-1}\theta^{N-1}+\cdots+a_0+a_{-1}\theta^{-1}+a_{-2}\theta^{-2}+\cdots,
\end{equation*}
where $N$ is an integer and every coefficient $a_n$ lies in $\F_q$. Two Laurent series are equal if all their coefficients are equal. We write $\F_q((1/\theta))$ for the set of all Laurent series in $1/\theta$ over $\F_q$.
\end{definition}

A Laurent series has finitely many positive powers of $\theta$ and possibly infinitely many negative ones, just as a decimal expansion has finitely many digits before the decimal point and possibly infinitely many after it. Laurent series are added coefficient by coefficient. They are multiplied like polynomials. The coefficient of $\theta^m$ in the product of $\sum_{i\leq N}a_i\theta^i$ and $\sum_{j\leq M}b_j\theta^j$ is
\begin{equation*}
 \sum_{i+j=m}a_ib_j.
\end{equation*}
This is a finite sum, because $i\leq N$ and $j\leq M$ force $m-M\leq i\leq N$. Addition never produces a carry, since the coefficients are added in $\F_q$. This is why the nuisance $0.999\ldots=1$ does not occur here. Different Laurent series are different elements.

\begin{example}\label{ex:geometric}
Let us check that
\begin{equation*}
 \frac1{\theta-1}=\theta^{-1}+\theta^{-2}+\theta^{-3}+\cdots.
\end{equation*}
To say that the right side is the inverse of $\theta-1$ means that its product with $\theta-1$ equals $1$. Multiplying out gives
\begin{equation*}
 (\theta-1)(\theta^{-1}+\theta^{-2}+\theta^{-3}+\cdots)=(1+\theta^{-1}+\theta^{-2}+\cdots)-(\theta^{-1}+\theta^{-2}+\theta^{-3}+\cdots)=1,
\end{equation*}
since every negative power of $\theta$ appears once with a plus sign and once with a minus sign. Compare this with $1/9=0.111\ldots$ in base $10$.
\end{example}

\begin{example}\label{ex:periodic}
In $\F_2((1/\theta))$ we expand $1/(\theta^2+\theta+1)$. We write $u=\theta^{-1}$, so that $\theta^2+\theta+1=\theta^2(1+u+u^2)$. In characteristic $2$ we have $(1+u+u^2)(1+u)=1+u^3$, so
\begin{equation*}
 \frac1{\theta^2+\theta+1}=\theta^{-2}\,\frac{1+u}{1+u^3}.
\end{equation*}
By the argument of Example~\ref{ex:geometric}, the inverse of $1+u^3$ is $1+u^3+u^6+\cdots$, where we use that $-1=1$ in $\F_2$. Multiplying out gives
\begin{equation*}
 \frac1{\theta^2+\theta+1}=\theta^{-2}+\theta^{-3}+\theta^{-5}+\theta^{-6}+\theta^{-8}+\theta^{-9}+\cdots.
\end{equation*}
The coefficients of $\theta^{-1},\theta^{-2},\theta^{-3},\ldots$ are $0,1,1,0,1,1,0,1,1,\ldots$, a repeating pattern. In the same way, the decimal expansion $1/7=0.142857142857\ldots$ repeats. As with decimal expansions, the expansion of every rational function eventually repeats, but we will not need this.
\end{example}

The size of a Laurent series is defined by its leading term, in the same way as for polynomials.

\begin{definition}
Let $x=\sum_{n\leq N}a_n\theta^n$ be a nonzero Laurent series with $a_N\neq0$. Its \emph{size} is $|x|=q^N$. The size of $0$ is $|0|=0$.
\end{definition}

So $|\theta^{-1}+\theta^{-2}+\cdots|=q^{-1}$, and a Laurent series is small exactly when its expansion starts with a large negative power of $\theta$. Two Laurent series are close exactly when their expansions agree for a long time. More precisely, $|x-y|\leq q^{-M}$ means that $x$ and $y$ have the same coefficient of $\theta^n$ for every $n>-M$.

\begin{lemma}\label{lem:size-laurent}
For all Laurent series $x$ and $y$,
\begin{equation*}
 |xy|=|x|\,|y|\qquad\text{and}\qquad|x+y|\leq\max\bigl(|x|,|y|\bigr).
\end{equation*}
\end{lemma}

\begin{proof}
The proof is the same as for polynomials in Lemma~\ref{lem:degree}. If $x$ has leading term $a\theta^N$ and $y$ has leading term $b\theta^M$, then the highest power of $\theta$ in $xy$ is $\theta^{N+M}$, with coefficient $ab\neq0$. And $x+y$ contains no power of $\theta$ higher than both $N$ and $M$.
\end{proof}

\section{When series converge}

With a size in hand, the definition of a limit applies to Laurent series. Here something remarkable happens. The harmonic series of Theorem~\ref{thm:harmonic} showed that in $\R$ a series can diverge although its terms become small. For Laurent series this cannot happen.

\begin{theorem}\label{thm:series}
A series $x_1+x_2+x_3+\cdots$ of Laurent series converges if and only if $|x_n|$ converges to $0$.
\end{theorem}

\begin{proof}
Suppose first that the series converges to $s$, and let $s_n$ be its partial sums. Then $x_n=s_n-s_{n-1}=(s_n-s)+(s-s_{n-1})$, so Lemma~\ref{lem:size-laurent} gives
\begin{equation*}
 |x_n|\leq\max\bigl(|s_n-s|,|s-s_{n-1}|\bigr).
\end{equation*}
Both sizes on the right become as small as we like when $n$ is large, so $|x_n|$ converges to $0$.

Conversely, suppose that $|x_n|$ converges to $0$. Fix an integer $M$. Then there is an $N$ such that $|x_n|<q^{-M}$ for all $n\geq N$. Such an $x_n$ has no term $\theta^m$ with $m\geq-M$. So for each power $\theta^m$ with $m\geq-M$, only the finitely many terms $x_1,\ldots,x_{N-1}$ can contain it. Since $M$ was arbitrary, every power of $\theta$ occurs in only finitely many of the $x_n$. We can therefore define a Laurent series $s$ whose coefficient of $\theta^m$ is the sum of the coefficients of $\theta^m$ in all the $x_n$, which is a finite sum. Only finitely many positive powers occur in $s$, because the sizes $|x_n|$ are bounded. Finally, for $n\geq N$ the difference $s-s_n$ is built from the terms $x_{n+1},x_{n+2},\ldots$, none of which contains $\theta^m$ with $m\geq-M$. Hence $|s-s_n|<q^{-M}$ for all $n\geq N$, and so the partial sums converge to $s$.
\end{proof}

This theorem makes analysis with Laurent series much simpler than analysis with real numbers. To know whether a series converges, we only have to check that its terms become small. The first consequence is the geometric series.

\begin{corollary}\label{cor:geometric}
Let $u$ be a Laurent series with $|u|<1$. Then
\begin{equation*}
 1+u+u^2+u^3+\cdots=\frac1{1-u}.
\end{equation*}
\end{corollary}

\begin{proof}
Since $|u|<1$ is a power of $q$, we have $|u|\leq q^{-1}$, and hence $|u^n|=|u|^n\leq q^{-n}$. So the terms become small, and by Theorem~\ref{thm:series} the series converges to some $s$. Its partial sums satisfy $(1-u)(1+u+\cdots+u^n)=1-u^{n+1}$. As $n$ grows, the left side converges to $(1-u)s$ and the right side converges to $1$. Hence $(1-u)s=1$.
\end{proof}

\begin{theorem}\label{thm:kinf-field}
Every nonzero Laurent series has an inverse. So $\F_q((1/\theta))$ is a field, and it contains $\F_q(\theta)$.
\end{theorem}

\begin{proof}
Let $x$ be a nonzero Laurent series with leading term $a\theta^N$. We can write
\begin{equation*}
 x=a\theta^N(1-u),\qquad\text{where }u=1-\frac x{a\theta^N}.
\end{equation*}
The series $x/(a\theta^N)$ starts with $1$, so in $u$ the constant terms cancel, and $|u|<1$. By Corollary~\ref{cor:geometric},
\begin{equation*}
 x^{-1}=a^{-1}\theta^{-N}(1+u+u^2+\cdots).
\end{equation*}
The remaining rules of a field hold for Laurent series because they hold for polynomials. In particular, every nonzero polynomial $g$ has an inverse Laurent series, so every rational function $f/g$ can be written as the Laurent series $f\cdot g^{-1}$.
\end{proof}

The proof also shows that the leading term of $g^{-1}$ is $b^{-1}\theta^{-m}$ when $g$ has leading term $b\theta^m$. So the size of the Laurent series of $f/g$ is $q^{\deg f-\deg g}$, which is the size of the second chapter. The two definitions agree.

We write
\begin{equation*}
 k_\infty=\F_q((1/\theta)).
\end{equation*}
It is the twin of $\R$. Every Laurent series is the limit of its truncations $a_N\theta^N+\cdots+a_{-n}\theta^{-n}$, which are rational functions, just as every real number is the limit of its finite decimal truncations. So $k_\infty$ is the completion of $k=\F_q(\theta)$. The symbol $\infty$ records which size was used. If we think of $\theta$ as a variable that grows without bound, a polynomial of larger degree grows faster, and its size measures this growth. Expansions in $1/\theta$ describe functions for large $\theta$, that is, near infinity.

\section{The shape of discs}

Theorem~\ref{thm:series} is the analytic side of the inequality $|x+y|\leq\max(|x|,|y|)$. There is also a geometric side, which shows how different $k_\infty$ looks from the number line.

\begin{definition}
Let $c\in k_\infty$ and let $r$ be a positive real number. The \emph{disc} with center $c$ and radius $r$ is
\begin{equation*}
 D(c,r)=\{x\in k_\infty: |x-c|\leq r\}.
\end{equation*}
\end{definition}

The same definition in $\R$ gives the interval from $c-r$ to $c+r$. Two such intervals can overlap partially, as in Figure~\ref{fig:intervals}, and an interval has exactly one center. In $k_\infty$ both of these fail.

\begin{figure}[ht]
\centering
\includegraphics{figures/intervals.pdf}
\caption{Two discs in $\R$ that overlap, while neither contains the other.}\label{fig:intervals}
\end{figure}

\begin{theorem}\label{thm:discs}
Let $D(c,r)$ and $D(c',r')$ be discs in $k_\infty$.
\begin{enumerate}
\item Every element of a disc is a center of it. That is, if $b\in D(c,r)$, then $D(b,r)=D(c,r)$.
\item If two discs have an element in common, then one of them contains the other.
\end{enumerate}
\end{theorem}

\begin{proof}
For the first statement, let $b\in D(c,r)$, so $|b-c|\leq r$. If $x\in D(c,r)$, then
\begin{equation*}
 |x-b|=|(x-c)+(c-b)|\leq\max\bigl(|x-c|,|c-b|\bigr)\leq r,
\end{equation*}
so $x\in D(b,r)$. The same argument with $b$ and $c$ exchanged shows that every element of $D(b,r)$ lies in $D(c,r)$. So the two discs are equal.

For the second statement, we may assume that $r\leq r'$, and we let $b$ be an element of both discs. By the first statement, $D(c,r)=D(b,r)$ and $D(c',r')=D(b,r')$. Every $x$ with $|x-b|\leq r$ also satisfies $|x-b|\leq r'$, so $D(b,r)$ is contained in $D(b,r')$. Hence $D(c,r)$ is contained in $D(c',r')$.
\end{proof}

These discs can be pictured concretely. Take $q=2$ and consider the disc $D(0,1)$, which consists of the Laurent series without positive powers of $\theta$,
\begin{equation*}
 x=a_0+a_{-1}\theta^{-1}+a_{-2}\theta^{-2}+\cdots,\qquad a_n\in\F_2.
\end{equation*}
Choosing the coefficients one at a time is like walking down a tree, as in Figure~\ref{fig:tree}. At the top we choose $a_0$, then $a_{-1}$, and so on, and each infinite path downwards is one Laurent series. Fixing the first $j$ coefficients determines a disc of radius $2^{-j}$, because two series agree in their first $j$ coefficients exactly when their difference has size at most $2^{-j}$. So the discs are the points of the tree, and the series inside a disc are the paths below its point. Theorem~\ref{thm:discs} can now be read off the picture. Any path below a point can serve as a center of its disc, and two points of a tree are either one below the other or have no paths in common.

\begin{figure}[ht]
\centering
\includegraphics{figures/tree.pdf}
\caption{The disc $D(0,1)$ in $\F_2((1/\theta))$ as a tree. The highlighted point and the paths below it form the disc $D(1,1/4)$, the series that begin with $1+0\cdot\theta^{-1}$.}\label{fig:tree}
\end{figure}

\section{What is still missing}

The real numbers fill the gaps of $\Q$, but some equations still have no solution in $\R$. The simplest is $x^2=-1$, which has no real solution because squares of real numbers are never negative. The same happens in $k_\infty$.

\begin{theorem}\label{thm:sqrt-theta}
There is no $x\in k_\infty$ with $x^2=\theta$.
\end{theorem}

\begin{proof}
A nonzero Laurent series $x$ has size $|x|=q^N$ for some integer $N$, and then $|x^2|=|x|^2=q^{2N}$ by Lemma~\ref{lem:size-laurent}. But $|\theta|=q^1$, and $1$ is not an even number. So $x^2$ can never equal $\theta$.
\end{proof}

For the real numbers, the solution is to add a new number $i$ with $i^2=-1$, which leads to the complex numbers. The next chapter does the same for $k_\infty$, and then asks which numbers can be reached by solving polynomial equations at all.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
$x^2=-1$ has no solution & $x^2=\theta$ has no solution\\
\end{twintable}

%% file: chapters/04-algebraic.tex
\chapter{Algebraic and transcendental numbers}\label{ch:algebraic}

The third chapter ended with two equations without solutions, $x^2=-1$ in $\R$ and $x^2=\theta$ in $k_\infty$. In this chapter we first enlarge both fields until every polynomial equation can be solved. Then we sort the numbers in the enlarged fields into two kinds. The numbers of the first kind are solutions of polynomial equations with coefficients in $\Q$, or in $k$ for the twin. The numbers of the second kind are not, and they are called transcendental. The numbers $e$ and $\pi$ are of the second kind, and the whole subject of these notes grew out of this fact.

\section{The complex numbers}

To solve $x^2=-1$ we add to $\R$ a new number $i$ with $i^2=-1$. The \emph{complex numbers} are the numbers $a+bi$ with $a,b\in\R$, and we write $\C$ for the set of them. They are added and multiplied by the usual rules together with $i^2=-1$, so
\begin{equation*}
 (a+bi)+(c+di)=(a+c)+(b+d)i,\qquad(a+bi)(c+di)=(ac-bd)+(ad+bc)i.
\end{equation*}
If $a+bi\neq0$, then
\begin{equation*}
 (a+bi)\cdot\frac{a-bi}{a^2+b^2}=\frac{a^2+b^2}{a^2+b^2}=1,
\end{equation*}
so every nonzero complex number has an inverse and $\C$ is a field. We picture $a+bi$ as the point $(a,b)$ of the plane, and its size $|a+bi|=\sqrt{a^2+b^2}$ is its distance from the origin. This size satisfies the same two rules as the absolute value on $\R$.

Adding the single number $i$ solves far more than the equation $x^2=-1$.

\begin{theorem}[Fundamental theorem of algebra]\label{thm:fta}
Every polynomial of positive degree with coefficients in $\C$ has a root in $\C$.
\end{theorem}

A field with this property is called \emph{algebraically closed}. We will use the theorem without proof, because its proofs need tools from analysis that play no other role in these notes. It has a consequence that we will use often.

\begin{lemma}\label{lem:roots}
Let $K$ be a field and let $P\in K[x]$ be a nonzero polynomial of degree $d$. Then $P$ has at most $d$ roots in $K$.
\end{lemma}

\begin{proof}
We argue by induction on $d$, which means that we prove the statement for $d=0$ and then show that it holds for $d$ whenever it holds for $d-1$. A nonzero constant has no roots, which settles $d=0$. Now let $d\geq1$. If $P$ has no root, there is nothing to prove. Otherwise, let $\alpha$ be a root. Division with remainder (Theorem~\ref{thm:division}) by $x-\alpha$ gives $P=(x-\alpha)Q+r$, where $r$ has degree less than $1$, so $r$ is a constant. Substituting $x=\alpha$ shows that $r=P(\alpha)=0$. So $P=(x-\alpha)Q$, where $Q$ has degree $d-1$. If $\beta\neq\alpha$ is another root of $P$, then $(\beta-\alpha)Q(\beta)=0$, and Lemma~\ref{lem:no-zero-divisors} gives $Q(\beta)=0$. So every root of $P$ other than $\alpha$ is a root of $Q$. By induction $Q$ has at most $d-1$ roots, and therefore $P$ has at most $d$.
\end{proof}

\section{The twin of the complex numbers}

For $k_\infty$ a single new element is not enough. Suppose that $L$ is a field containing $k_\infty$, with a size that agrees with the size of $k_\infty$ and satisfies the two rules $|xy|=|x|\,|y|$ and $|x+y|\leq\max(|x|,|y|)$. If $x\in L$ solves $x^n=\theta$, then $|x|^n=|\theta|=q$, so
\begin{equation*}
 |x|=q^{1/n}.
\end{equation*}
In $k_\infty$ every nonzero size is an integer power of $q$. To solve the equations $x^n=\theta$ for all $n$ at once, we need elements whose sizes are the powers $q^{1/2}$, $q^{1/3}$, $q^{1/4}$, and so on. One can show that no finite list of new elements produces all of these.

The enlargement is therefore made in two steps. We state the results without proof. Proofs can be found in the books of Goss \cite{goss1996}, Thakur \cite{thakur2004} and Papikian \cite{papikian2023}.
\begin{enumerate}
\item There is a field $\overline{k_\infty}$ that contains $k_\infty$ and is algebraically closed, and in which every element is a root of a nonzero polynomial with coefficients in $k_\infty$. It is called the \emph{algebraic closure} of $k_\infty$.
\item The size of $k_\infty$ extends in exactly one way to $\overline{k_\infty}$ so that the two rules still hold. The sizes of nonzero elements are then the powers $q^r$ with $r\in\Q$.
\item Unlike $k_\infty$, the field $\overline{k_\infty}$ has gaps. There are sequences in it whose terms come closer and closer to each other but which have no limit in it. Filling these gaps, as $\R$ fills the gaps of $\Q$, gives a field $\C_\infty$.
\item The field $\C_\infty$ is still algebraically closed, and its size still satisfies the two rules.
\end{enumerate}
The field $\C_\infty$ is the twin of $\C$. The complex numbers are reached from $\R$ in one step, by adding $i$. The field $\C_\infty$ is reached from $k_\infty$ in two steps, and it is much larger than $k_\infty$. Figure~\ref{fig:ladders} shows the two constructions side by side.

\begin{figure}[ht]
\centering
\includegraphics{figures/ladders.pdf}
\caption{From $\Q$ to $\C$ and from $k$ to $\C_\infty$.}\label{fig:ladders}
\end{figure}
 Because the size still satisfies $|x+y|\leq\max(|x|,|y|)$, everything we proved in the third chapter about discs remains true in $\C_\infty$, with the same proofs. Theorem~\ref{thm:series} on series also remains true in $\C_\infty$. Its proof in the third chapter uses Laurent expansions, which elements of $\C_\infty$ do not have. In $\C_\infty$ the theorem follows from the fact that $\C_\infty$ has no gaps, and we use it without proof.

\begin{example}
The equation $x^2=\theta$ has a solution $\sqrt\theta$ in $\C_\infty$, and $|\sqrt\theta|=q^{1/2}$. In characteristic $2$ something unusual happens. There,
\begin{equation*}
 (x-\sqrt\theta)^2=x^2-2\sqrt\theta\,x+\theta=x^2+\theta=x^2-\theta,
\end{equation*}
because $2=0$ and $-\theta=\theta$. So $\sqrt\theta$ is the only root of $x^2-\theta$, and it is a double root. Over $\C$, the equation $x^2=a$ with $a\neq0$ always has two different solutions.
\end{example}

\section{Algebraic and transcendental numbers}

We now sort the elements of $\C$ and of $\C_\infty$ into two kinds. To treat both columns of our table at once, we let $K$ stand for $\Q$ or for $k$, and we let $L$ stand for $\C$ or for $\C_\infty$, respectively.

\begin{definition}
An element $\alpha\in L$ is \emph{algebraic} over $K$ if there is a nonzero polynomial $P$ with coefficients in $K$ such that $P(\alpha)=0$. Otherwise $\alpha$ is \emph{transcendental} over $K$.
\end{definition}

Multiplying $P$ by a common denominator of its coefficients does not change its roots. So we may always take the coefficients of $P$ in $\Z$ when $K=\Q$, and in $\F_q[\theta]$ when $K=k$.

\begin{example}
The numbers $\sqrt2$, $i$ and $(1+\sqrt5)/2$ are algebraic over $\Q$, since they are roots of $x^2-2$, $x^2+1$ and $x^2-x-1$. Every element $a$ of $K$ is algebraic, since it is a root of $x-a$. In $\C_\infty$, the element $\sqrt\theta$ is algebraic over $k$, since it is a root of $x^2-\theta$.
\end{example}

\begin{example}
The number $\alpha=\sqrt2+\sqrt3$ is algebraic over $\Q$. Squaring gives $\alpha^2=5+2\sqrt6$, so $(\alpha^2-5)^2=24$. Multiplying out shows that $\alpha$ is a root of $x^4-10x^2+1$.
\end{example}

The last example is an instance of a general fact, which we state without proof. Sums, differences, products and quotients of algebraic elements are again algebraic. So the algebraic elements of $\C$ form a field, which is written $\overline\Q$, and the algebraic elements of $\C_\infty$ over $k$ form a field, which is written $\overline k$.

For a long time it was not known whether transcendental numbers exist at all. In 1844 Liouville constructed the first numbers that were proved to be transcendental, and he published the details in 1851 \cite{liouville1851}. Hermite proved in 1873 that $e$ is transcendental \cite{hermite1873}, and Lindemann proved in 1882 that $\pi$ is transcendental \cite{lindemann1882}. Lindemann's theorem settled a problem from ancient Greece. Every length that can be constructed with ruler and compass is algebraic, so a square with the same area as a circle of radius $1$, whose side would be $\sqrt\pi$, cannot be constructed.

\section{Most numbers are transcendental}

In 1874 Cantor showed that transcendental numbers exist without exhibiting a single one \cite{cantor1874}. His idea was to compare how many algebraic and how many real numbers there are. The argument below is a simpler version that Cantor found later.

\begin{definition}
A set is \emph{countable} if its elements can be written as a list $x_1,x_2,x_3,\ldots$, finite or infinite, in which every element appears.
\end{definition}

The natural numbers are countable, and so are the integers, which can be listed as $0,1,-1,2,-2,3,-3,\ldots$.

\begin{lemma}\label{lem:alg-countable}
The algebraic real numbers are countable.
\end{lemma}

\begin{proof}
For a nonzero polynomial $P=a_dx^d+\cdots+a_1x+a_0$ with integer coefficients and $a_d\neq0$, we define its \emph{height} to be the integer $d+|a_0|+|a_1|+\cdots+|a_d|$. For each $n$ there are only finitely many such polynomials of height $n$, because the degree and the coefficients are bounded by $n$. By Lemma~\ref{lem:roots}, each of them has finitely many roots. So we can list the real roots of all polynomials of height $1$, then those of height $2$ that are not yet listed, and so on. Every algebraic real number is a root of some polynomial with integer coefficients, so it appears in the list.
\end{proof}

\begin{theorem}\label{thm:R-uncountable}
The real numbers are not countable.
\end{theorem}

\begin{proof}
Let $x_1,x_2,x_3,\ldots$ be any list of real numbers. We construct a real number $y$ that is not in the list, which shows that no list contains all real numbers. For each $n$ we fix a decimal expansion of $x_n$ and look at its $n$-th digit after the decimal point. We let the $n$-th digit of $y=0.y_1y_2y_3\ldots$ be $y_n=5$ if that digit is not $5$, and $y_n=4$ if it is $5$. Then $y$ differs from $x_n$ in the $n$-th digit, for every $n$. Since $y$ uses only the digits $4$ and $5$, it has no second decimal expansion ending in zeros or in nines. So $y$ differs from every $x_n$.
\end{proof}

Together, Lemma~\ref{lem:alg-countable} and Theorem~\ref{thm:R-uncountable} show that there are real numbers that are not algebraic, since otherwise the real numbers would be countable. In fact the algebraic real numbers can be listed and the real numbers cannot, and in this sense almost every real number is transcendental. The same arguments show that almost every element of $k_\infty$ is transcendental over $k$.

This does not help with any particular number. Knowing that a number chosen at random is almost surely transcendental tells us nothing about whether $e$, $\pi$ or $e+\pi$ is. Proving that a specific number is transcendental is the hard part, and it is the subject of the rest of these notes.

\section{Liouville's numbers}

Liouville's idea is that algebraic numbers cannot be approximated too well by fractions. His argument works in both columns of the table at once. We let $A$ stand for $\Z$ or for $\F_q[\theta]$, we let $K$ be $\Q$ or $k$, and we let $K_\infty$ be $\R$ or $k_\infty$, respectively. The argument rests on one simple fact. A nonzero element of $A$ has size at least $1$. For integers this is clear, and a nonzero polynomial has size $q^{\deg f}\geq1$.

\begin{theorem}[{Liouville \cite{liouville1851}}]\label{thm:liouville}
Let $\alpha\in K_\infty$ be a root of a nonzero polynomial $P$ of degree $d$ with coefficients in $A$. Then there is a positive real number $c$ such that
\begin{equation*}
 \Bigl|\alpha-\frac ab\Bigr|\geq\frac c{|b|^d}
\end{equation*}
for all $a,b\in A$ with $b\neq0$ and $a/b\neq\alpha$.
\end{theorem}

\begin{proof}
Write $\beta=a/b$. We find a $c$ that works in three cases.

First, suppose that $\beta$ is a root of $P$. By Lemma~\ref{lem:roots} there are only finitely many such $\beta$ other than $\alpha$. Let $\delta$ be the smallest of the distances $|\alpha-\beta|$ for these roots, or $\delta=1$ if there are none. Since $|b|\geq1$, we have $|\alpha-\beta|\geq\delta\geq\delta/|b|^d$.

Second, suppose that $|\alpha-\beta|\geq1$. Then $|\alpha-\beta|\geq1/|b|^d$.

Third, suppose that $P(\beta)\neq0$ and $|\alpha-\beta|<1$. Write $P=p_dx^d+\cdots+p_1x+p_0$. Then
\begin{equation*}
 b^dP(\beta)=p_da^d+p_{d-1}a^{d-1}b+\cdots+p_0b^d
\end{equation*}
is a nonzero element of $A$, so its size is at least $1$, and hence $|P(\beta)|\geq1/|b|^d$. On the other hand, $P(\alpha)=0$, so
\begin{equation*}
 P(\beta)=P(\beta)-P(\alpha)=\sum_{j=1}^dp_j(\beta^j-\alpha^j)=(\beta-\alpha)\sum_{j=1}^dp_j\bigl(\beta^{j-1}+\beta^{j-2}\alpha+\cdots+\alpha^{j-1}\bigr).
\end{equation*}
Let $R=|\alpha|+1$. Then $|\beta|\leq R$, and the size of the last sum is at most $M=\sum_{j=1}^dj\,|p_j|\,R^{j-1}$, which depends only on $P$ and $\alpha$. Putting the two estimates together gives
\begin{equation*}
 \frac1{|b|^d}\leq|P(\beta)|\leq M\,|\alpha-\beta|.
\end{equation*}
So $|\alpha-\beta|\geq(1/M)/|b|^d$.

Taking $c$ to be the smallest of $\delta$, $1$ and $1/M$ gives a constant that works in all three cases.
\end{proof}

The theorem says that a number that can be approximated very well by fractions cannot be algebraic. Liouville used it to write down transcendental numbers.

\begin{corollary}\label{cor:liouville-number}
The real number
\begin{equation*}
 L=\sum_{n\geq1}10^{-n!}=0.110001000000000000000001000\ldots
\end{equation*}
is transcendental over $\Q$, and the Laurent series
\begin{equation*}
 \lambda=\sum_{n\geq1}\theta^{-n!}=\theta^{-1}+\theta^{-2}+\theta^{-6}+\theta^{-24}+\cdots
\end{equation*}
is transcendental over $k$.
\end{corollary}

\begin{proof}
We begin with $\lambda$. Suppose that it is a root of a nonzero polynomial of degree $d$ with coefficients in $\F_q[\theta]$, and let $c$ be the constant of Theorem~\ref{thm:liouville}. For an integer $m$, we cut the series after the term $\theta^{-m!}$. This gives the rational function $a/b$ with
\begin{equation*}
 b=\theta^{m!},\qquad a=\sum_{n=1}^m\theta^{m!-n!}.
\end{equation*}
The difference $\lambda-a/b=\theta^{-(m+1)!}+\theta^{-(m+2)!}+\cdots$ is not zero, and its size is $q^{-(m+1)!}$. Since $|b|^d=q^{d\cdot m!}$ and $(m+1)!=(m+1)\cdot m!$, Theorem~\ref{thm:liouville} gives
\begin{equation*}
 q^{-(m+1)\cdot m!}\geq c\,q^{-d\cdot m!},\qquad\text{that is,}\qquad c\leq q^{-(m+1-d)\cdot m!}.
\end{equation*}
The right side becomes as small as we like when $m$ grows, while $c$ is a fixed positive number. This is a contradiction.

For $L$ the argument is the same, with $10$ in place of $\theta$. The only difference is that the tail $10^{-(m+1)!}+10^{-(m+2)!}+\cdots$ is not exactly its first term. It is less than twice its first term, since the later terms are much smaller, and the extra factor $2$ does not affect the conclusion.
\end{proof}

\section{Where the twins part ways}

Liouville's theorem allows an algebraic number of degree $d$ to be approximated with the exponent $d$. For real numbers, much more is true. In 1955 Roth proved that the exponent can be taken to be just above $2$, whatever the degree \cite{roth1955}. Precisely, if $\alpha$ is a real algebraic number that is not a fraction and $\varepsilon>0$, then there are only finitely many fractions $a/b$ with
\begin{equation*}
 \Bigl|\alpha-\frac ab\Bigr|<\frac1{|b|^{2+\varepsilon}}.
\end{equation*}
Roth received the Fields Medal for this theorem in 1958. In 1949, before Roth's theorem was known, Mahler had observed that its twin in positive characteristic is false \cite{mahler1949}. The following example shows why.

\begin{theorem}\label{thm:mahler}
Let $q=p$ be a prime with $p\geq3$, and let
\begin{equation*}
 \alpha=\sum_{n\geq0}\theta^{-p^n}=\theta^{-1}+\theta^{-p}+\theta^{-p^2}+\cdots\in k_\infty.
\end{equation*}
Then $\alpha$ is algebraic over $k$ and does not lie in $k$, and there are infinitely many rational functions $a/b$ with $|\alpha-a/b|=1/|b|^p$.
\end{theorem}

\begin{proof}
We first show that $\alpha^p=\alpha-\theta^{-1}$. Let $s_m=\sum_{n=0}^m\theta^{-p^n}$ be the partial sums. By Theorem~\ref{thm:frobenius}, raising to the power $p$ can be applied to each term of a finite sum, and $(\theta^{-p^n})^p=\theta^{-p^{n+1}}$. So
\begin{equation*}
 s_m^p=\sum_{n=0}^m\theta^{-p^{n+1}}=s_{m+1}-\theta^{-1}.
\end{equation*}
Again by Theorem~\ref{thm:frobenius}, $\alpha^p-s_m^p=(\alpha-s_m)^p$, whose size is $|\alpha-s_m|^p$. This becomes small as $m$ grows, so $s_m^p$ converges to $\alpha^p$. The right side converges to $\alpha-\theta^{-1}$. Hence $\alpha^p=\alpha-\theta^{-1}$, and multiplying by $\theta$ shows that $\alpha$ is a root of the polynomial $\theta x^p-\theta x+1$, whose coefficients lie in $\F_p[\theta]$. So $\alpha$ is algebraic over $k$.

Next, the partial sum $s_m$ is a rational function $a/b$ with $b=\theta^{p^m}$, and
\begin{equation*}
 \Bigl|\alpha-\frac ab\Bigr|=\bigl|\theta^{-p^{m+1}}+\theta^{-p^{m+2}}+\cdots\bigr|=q^{-p^{m+1}}=\frac1{|b|^p}.
\end{equation*}
This gives infinitely many different rational functions with the stated property, one for each $m$.

Finally, suppose that $\alpha=r/s$ with $r,s\in\F_p[\theta]$. For each of the rational functions $a/b$ above, the difference $\alpha-a/b=(rb-as)/(sb)$ is not zero, so $rb-as$ is a nonzero polynomial and has size at least $1$. Hence
\begin{equation*}
 \frac1{|b|^p}=\Bigl|\alpha-\frac ab\Bigr|\geq\frac1{|s|\,|b|},
\end{equation*}
that is, $|b|^{p-1}\leq|s|$. But $|b|=q^{p^m}$ grows without bound as $m$ grows, which is a contradiction. So $\alpha$ does not lie in $k$.
\end{proof}

Since $p\geq3$, the exponent $p$ is larger than $2+\varepsilon$ for small $\varepsilon$, and so the twin of Roth's theorem fails for $\alpha$. The cause is the same identity $(a+b)^p=a^p+b^p$ that we met in the second chapter. It makes $\alpha^p$ look almost exactly like $\alpha$, and this produces an algebraic equation for a number with very long gaps in its expansion. Methods that rely on approximation by fractions therefore behave differently in the two columns, and this is one reason why transcendence in positive characteristic needs methods of its own.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
\end{twintable}

%% file: chapters/05-schanuel.tex
\chapter{The exponential function and Schanuel's conjecture}\label{ch:schanuel}
\chaptermark{Exponential function and Schanuel}

The fourth chapter showed that $e$ and $\pi$ are transcendental, without saying where these two numbers come from. Both come from a single function, the exponential function. In this chapter we introduce it, and we see how it ties $e$ and $\pi$ together. Then we ask a finer question than transcendence. Can several numbers satisfy a polynomial equation together, even if each of them is transcendental? Schanuel's conjecture gives a complete answer for the values of the exponential function, and it was proved in 2026. With it, the left column of our table is complete.

\section{The exponential function}

For a complex number $z$ we define
\begin{equation*}
 e^z=\sum_{n\geq0}\frac{z^n}{n!}=1+z+\frac{z^2}{2}+\frac{z^3}{6}+\frac{z^4}{24}+\cdots,
\end{equation*}
where $0!=1$. This series converges for every $z\in\C$. Indeed, once $n\geq2|z|$, each term is obtained from the previous one by multiplying by $z/(n+1)$, whose size is at most $\frac12$. So the terms eventually shrink at least as fast as those of the geometric series $1+\frac12+\frac14+\cdots$, and one can show that such a series converges in $\C$. The function $z\mapsto e^z$ is the \emph{exponential function}, and its value at $1$ is the number
\begin{equation*}
 e=1+1+\frac12+\frac16+\frac1{24}+\cdots=2.718281828\ldots.
\end{equation*}

The exponential function turns addition into multiplication.

\begin{theorem}\label{thm:exp-add}
For all $z,w\in\C$ we have $e^{z+w}=e^ze^w$.
\end{theorem}

\begin{proof}
We multiply the two series and collect the terms in which the powers of $z$ and $w$ add up to $n$. Multiplying convergent series term by term in this way is allowed here, which we accept without proof. The collected terms are
\begin{equation*}
 \sum_{j+l=n}\frac{z^j}{j!}\,\frac{w^l}{l!}=\frac1{n!}\sum_{j=0}^n\binom nj z^jw^{n-j}=\frac{(z+w)^n}{n!},
\end{equation*}
by the binomial theorem. Summing over $n$ gives $e^ze^w=e^{z+w}$.
\end{proof}

For real $z$ the exponential function is the familiar one. It is positive, it increases, and it takes the value $1$ only at $z=0$. Its inverse on the positive real numbers is the natural logarithm, written $\log$, so that $e^{\log x}=x$ for $x>0$.

For imaginary arguments the exponential function moves around a circle. For a real number $t$,
\begin{equation*}
 e^{it}=\cos t+i\sin t.
\end{equation*}
This is \emph{Euler's formula}. It follows by separating the even and odd terms of the series for $e^{it}$, which turn out to be the series for $\cos t$ and $\sin t$, and we will not derive it here. It says that $e^{it}$ is the point of the unit circle at angle $t$, measured in radians, as in Figure~\ref{fig:circle}. A full turn of the circle is the angle $2\pi$, and half a turn gives
\begin{equation*}
 e^{i\pi}=-1.
\end{equation*}

\begin{figure}[ht]
\centering
\includegraphics{figures/circle.pdf}
\caption{The point $e^{it}$ lies on the unit circle at angle $t$.}\label{fig:circle}
\end{figure}

This is where $e$ and $\pi$ meet. The next theorem shows that $\pi$ is built into the exponential function. We write $2\pi i\Z$ for the set $\{2\pi in:n\in\Z\}$ of integer multiples of $2\pi i$.

\begin{theorem}\label{thm:exp-kernel}
For $z\in\C$ we have $e^z=1$ if and only if $z\in2\pi i\Z$. Consequently, $e^{z+w}=e^z$ for all $z$ exactly when $w\in2\pi i\Z$.
\end{theorem}

\begin{proof}
Write $z=a+bi$ with $a,b\in\R$. By Theorem~\ref{thm:exp-add} and Euler's formula, $e^z=e^a(\cos b+i\sin b)$. This number has size $e^a$, because $\cos^2b+\sin^2b=1$. So if $e^z=1$, then $e^a=1$, hence $a=0$, and then $\cos b+i\sin b=1$, which means that $b$ is a whole number of full turns, $b=2\pi n$ with $n\in\Z$. Conversely, $e^{2\pi in}=\cos(2\pi n)+i\sin(2\pi n)=1$. The second statement follows from the first, since $e^{z+w}=e^ze^w$ equals $e^z$ exactly when $e^w=1$.
\end{proof}

The elements of $2\pi i\Z$ are called the \emph{periods} of the exponential function. So $e$ is the value of the exponential function at $1$, and $2\pi i$ is its basic period. Both numbers come from the same function, and it is natural to expect that this is the only connection between them.

\section{Algebraic relations}

A number is transcendental if it satisfies no polynomial equation with rational coefficients. We now ask the same question about several numbers at once. For this we need polynomials in several variables, such as
\begin{equation*}
 x^2y-3xy+\tfrac12y^3-7.
\end{equation*}
In general, a polynomial in the variables $x_1,\ldots,x_n$ with coefficients in $\Q$ is a finite sum of terms $c\,x_1^{m_1}\cdots x_n^{m_n}$ with $c\in\Q$ and $m_1,\ldots,m_n\in\N$. It is the zero polynomial if all its coefficients are zero.

\begin{definition}
Complex numbers $\alpha_1,\ldots,\alpha_n$ are \emph{algebraically dependent} over $\Q$ if there is a nonzero polynomial $P$ in $n$ variables with coefficients in $\Q$ such that $P(\alpha_1,\ldots,\alpha_n)=0$. Such an equation is called an \emph{algebraic relation} among them. Otherwise they are \emph{algebraically independent} over $\Q$.
\end{definition}

For a single number, algebraically independent means transcendental. Here are some examples with two numbers.
\begin{itemize}
\item The numbers $e$ and $e^2$ are algebraically dependent, because they satisfy $P(e,e^2)=0$ for $P=y-x^2$. Each of them is transcendental, but together they are tied by an algebraic relation.
\item The numbers $\pi$ and $\pi^3+\sqrt2$ are algebraically dependent, through $(y-x^3)^2-2=0$.
\item The numbers $e$ and $\pi$ were proved to be algebraically independent in 2026, as we will see in Section~\ref{sec:schanuel}. Until then, nobody could exclude a relation such as $e^5\pi-2e\pi^3+e=1$.
\end{itemize}

Algebraic independence of two numbers says much more than transcendence of each of them. For example, it gives the transcendence of their sum and their product.

\begin{proposition}\label{prop:sum-product}
If $\alpha$ and $\beta$ are algebraically independent over $\Q$, then $\alpha+\beta$ and $\alpha\beta$ are transcendental. In particular, this holds for $\alpha=e$ and $\beta=\pi$.
\end{proposition}

\begin{proof}
Suppose that $\alpha+\beta$ is a root of a nonzero polynomial $P(x)=c_dx^d+\cdots+c_0$ with rational coefficients and $c_d\neq0$. Then the polynomial $Q(x,y)=P(x+y)$ in two variables satisfies $Q(\alpha,\beta)=0$. It is not the zero polynomial, because when we multiply it out, the coefficient of $x^d$ is $c_d\neq0$. This is an algebraic relation between $\alpha$ and $\beta$, which is impossible. For the product we use $Q(x,y)=P(xy)$ instead, in which the coefficient of $x^dy^d$ is $c_d\neq0$.
\end{proof}

A weaker statement was known long before. At least one of $e+\pi$ and $e\pi$ is transcendental. If both were algebraic, then $e$ and $\pi$, which are the two roots of
\begin{equation*}
 x^2-(e+\pi)x+e\pi=(x-e)(x-\pi),
\end{equation*}
would be roots of a polynomial with algebraic coefficients. A root of such a polynomial is again algebraic, a fact that we state without proof, and this contradicts the transcendence of $e$. But this argument cannot tell which of the two numbers is transcendental.

To count how many independent numbers a list contains, we use the following notion. For complex numbers $\alpha_1,\ldots,\alpha_m$ we write $\Q(\alpha_1,\ldots,\alpha_m)$ for the smallest field inside $\C$ that contains $\Q$ and all the $\alpha_j$. It consists of all the numbers that can be obtained from $\alpha_1,\ldots,\alpha_m$ and the rational numbers by adding, subtracting, multiplying and dividing.

\begin{definition}
The \emph{transcendence degree} of $\Q(\alpha_1,\ldots,\alpha_m)$ over $\Q$, written
\begin{equation*}
 \operatorname{trdeg}_\Q\Q(\alpha_1,\ldots,\alpha_m),
\end{equation*}
is the largest number of elements among $\alpha_1,\ldots,\alpha_m$ that are algebraically independent over $\Q$.
\end{definition}

The transcendence degree is the number of truly independent numbers in the list. One can show that it depends only on the field $\Q(\alpha_1,\ldots,\alpha_m)$ and not on the list that generates it. In particular, adding an algebraic number to the list does not change it. We state these facts without proof. Some examples are
\begin{equation*}
 \operatorname{trdeg}_\Q\Q(\sqrt2)=0,\qquad\operatorname{trdeg}_\Q\Q(e,e^2)=1,\qquad\operatorname{trdeg}_\Q\Q(e,e^2,\sqrt2)=1.
\end{equation*}

\section{A century of results}

The transcendence of $e$ and $\pi$ in the fourth chapter is part of a longer story, which we summarize here. Lindemann proved more than the transcendence of $\pi$. He proved that $e^\alpha$ is transcendental for every nonzero algebraic number $\alpha$. This gives the transcendence of $\pi$ in one line. If $\pi$ were algebraic, then so would be $i\pi$, and then $e^{i\pi}=-1$ would be transcendental, which it is not.

Weierstrass extended Lindemann's theorem in 1885 \cite{weierstrass1885}. To state his result we need one more notion. Complex numbers $z_1,\ldots,z_n$ are \emph{linearly independent} over $\Q$ if the only rational numbers $c_1,\ldots,c_n$ with
\begin{equation*}
 c_1z_1+\cdots+c_nz_n=0
\end{equation*}
are $c_1=\cdots=c_n=0$. For example, $1$ and $2$ are linearly dependent, since $2\cdot1-1\cdot2=0$. The numbers $1$ and $\sqrt2$ are linearly independent, because $c_1+c_2\sqrt2=0$ with $c_2\neq0$ would make $\sqrt2=-c_1/c_2$ a fraction. The numbers $\log2$ and $\log3$ are linearly independent as well. If $c_1\log2+c_2\log3=0$ with rational $c_1,c_2$ not both zero, we may multiply by a common denominator and assume that $c_1$ and $c_2$ are integers. Applying the exponential function gives $2^{c_1}3^{c_2}=1$, which contradicts unique factorization.

\begin{theorem}[{Lindemann-Weierstrass \cite{lindemann1882,weierstrass1885}}]\label{thm:lw}
If $\alpha_1,\ldots,\alpha_n$ are algebraic numbers that are linearly independent over $\Q$, then $e^{\alpha_1},\ldots,e^{\alpha_n}$ are algebraically independent over $\Q$.
\end{theorem}

In 1900 Hilbert asked whether $2^{\sqrt2}$ is transcendental, as the seventh problem in his famous list. Gelfond and Schneider answered the question independently in 1934 \cite{gelfond1934,schneider1935}. If $a$ and $b$ are algebraic numbers, $a\neq0,1$, and $b$ is not a fraction, then $a^b=e^{b\log a}$ is transcendental, for every choice of the logarithm $\log a$, that is, for every complex number $\log a$ with $e^{\log a}=a$. Taking $a=-1$, $\log a=i\pi$ and $b=-i$ shows that
\begin{equation*}
 e^\pi=e^{(-i)(i\pi)}
\end{equation*}
is transcendental. In 1996 Nesterenko proved that $\pi$ and $e^\pi$ are even algebraically independent \cite{nesterenko1996}.

Each of these results answers one question with its own method. None of them could decide whether $e$ and $\pi$ are algebraically independent.

\section{Schanuel's conjecture}\label{sec:schanuel}

In the 1960s, Schanuel proposed a single statement that contains all of the results above. It first appeared in print in Lang's book on transcendental numbers \cite{lang1966}.

\begin{theorem}[Schanuel's conjecture]\label{thm:schanuel}
If $z_1,\ldots,z_n\in\C$ are linearly independent over $\Q$, then
\begin{equation*}
 \operatorname{trdeg}_\Q\Q\bigl(z_1,\ldots,z_n,e^{z_1},\ldots,e^{z_n}\bigr)\geq n.
\end{equation*}
\end{theorem}

The statement compares $2n$ numbers, the arguments $z_j$ and the values $e^{z_j}$, and it says that at least $n$ of them are algebraically independent. Each value $e^{z_j}$ is determined by its argument $z_j$ through the exponential function, so one cannot expect more than $n$ independent numbers in general. The conjecture says that the exponential function never creates further algebraic relations. The hypothesis of linear independence cannot be dropped. For $z_1=1$ and $z_2=2$, the four numbers $1,2,e,e^2$ have transcendence degree only $1$, because $e^2$ is the square of $e$. This relation comes from the linear relation $z_2=2z_1$ and Theorem~\ref{thm:exp-add}.

In December 2026, OpenAI released a proof of Schanuel's conjecture, together with a version of the proof that has been checked line by line by a computer \cite{openai2026schanuel}. This is why we have stated it as a theorem, even though it is still known by its old name. Its consequences include everything that we have seen in this chapter, and much more.

\begin{corollary}\label{cor:schanuel-consequences}
The following statements hold.
\begin{enumerate}
\item If $\alpha$ is a nonzero algebraic number, then $e^\alpha$ is transcendental.
\item The numbers $e$ and $\pi$ are algebraically independent over $\Q$.
\item The numbers $e+\pi$ and $e\pi$ are transcendental.
\item The number $e^e$ is transcendental.
\end{enumerate}
\end{corollary}

\begin{proof}
For the first statement, we apply Theorem~\ref{thm:schanuel} with $n=1$ and $z_1=\alpha$, which is linearly independent because $\alpha\neq0$. It gives $\operatorname{trdeg}_\Q\Q(\alpha,e^\alpha)\geq1$. Since $\alpha$ is algebraic, removing it from the list does not change the transcendence degree, so $\operatorname{trdeg}_\Q\Q(e^\alpha)\geq1$. This means that $e^\alpha$ is transcendental.

For the second statement, we take $n=2$, $z_1=1$ and $z_2=i\pi$. These are linearly independent, because $c_1+c_2i\pi=0$ with rational $c_1,c_2$ forces the real part $c_1$ and the imaginary part $c_2\pi$ to vanish. Since $e^{i\pi}=-1$, the theorem gives
\begin{equation*}
 \operatorname{trdeg}_\Q\Q(1,i\pi,e,-1)\geq2.
\end{equation*}
The numbers $1$ and $-1$ are rational, so the field is $\Q(e,i\pi)$. Adding the algebraic number $i$ does not change the transcendence degree, and $\Q(e,i\pi,i)=\Q(e,\pi,i)$. Removing $i$ again shows that $\operatorname{trdeg}_\Q\Q(e,\pi)\geq2$. So both $e$ and $\pi$ are needed, which means that they are algebraically independent.

The third statement follows from the second and Proposition~\ref{prop:sum-product}.

For the fourth statement, we take $n=2$, $z_1=1$ and $z_2=e$. These are linearly independent, because $e$ is not a fraction. The theorem gives $\operatorname{trdeg}_\Q\Q(1,e,e,e^e)\geq2$, so $\operatorname{trdeg}_\Q\Q(e,e^e)=2$. In particular $e^e$ is not algebraic, since otherwise the transcendence degree would be at most $1$.
\end{proof}

The left column of our table now contains its two most famous numbers, the function that produces them, and a complete description of their algebraic relations. The right column has its own exponential function, built by Carlitz in 1935, with its own versions of $e$ and $\pi$. It also has its own version of Schanuel's conjecture, proposed by Denis in 1995. These are the subject of the next chapter.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
the exponential function $e^z$ & next chapter\\
$e$ and the periods $2\pi i\Z$ & next chapter\\
Schanuel's conjecture & Denis's conjecture, next chapter\\
\end{twintable}

%% file: chapters/06-carlitz.tex
\chapter{The Carlitz exponential}\label{ch:carlitz}

The fifth chapter built $e$ and $\pi$ from the exponential function. In this chapter we build their twins in the right column. The obvious attempt, copying the series $\sum z^n/n!$ into $\C_\infty$, does not work, and the reason points to the right construction. The result is the Carlitz exponential, introduced by Carlitz in 1935 \cite{carlitz1935}. Its value at $1$ and its period are the twins of $e$ and $2\pi i$, and the question whether they are algebraically independent is the twin of the question about $e$ and $\pi$.

\section{Why the usual exponential fails}

In $\C_\infty$ the number $p$, meaning $1$ added to itself $p$ times, is $0$. So the factorial $p!=1\cdot2\cdots p$ is $0$ as well, and the term $z^p/p!$ of the exponential series would require dividing by $0$. The same happens for every term after it. The series $\sum z^n/n!$ therefore has no meaning in characteristic $p$.

The way out is to look at what the exponential function does. It turns addition into multiplication, $e^{z+w}=e^ze^w$. In characteristic $p$ there is a large supply of functions that turn addition into addition. By Theorem~\ref{thm:frobenius} we have $(z+w)^q=z^q+w^q$, so the power $z^q$ respects addition, and so does every power $z^{q^j}$. Carlitz built his exponential from these powers alone.

These powers also respect multiplication by elements of $\F_q$, because of the following fact.

\begin{lemma}\label{lem:fermat}
Every element $c$ of $\F_q$ satisfies $c^q=c$.
\end{lemma}

\begin{proof}
For $c=0$ this is clear, so let $c\neq0$, and let $b_1,\ldots,b_{q-1}$ be the nonzero elements of $\F_q$. The products $cb_1,\ldots,cb_{q-1}$ are again nonzero, by Lemma~\ref{lem:no-zero-divisors}, and they are all different, since $cb_i=cb_j$ gives $b_i=b_j$ after multiplying by $c^{-1}$. So they are the same $q-1$ elements in a different order, and their product is the same:
\begin{equation*}
 (cb_1)(cb_2)\cdots(cb_{q-1})=b_1b_2\cdots b_{q-1}.
\end{equation*}
The left side equals $c^{q-1}b_1\cdots b_{q-1}$. Dividing by the nonzero element $b_1\cdots b_{q-1}$ gives $c^{q-1}=1$, and multiplying by $c$ gives $c^q=c$.
\end{proof}

For $q=p$ this is Fermat's little theorem. It shows that $(cz)^{q^j}=c\,z^{q^j}$ for every $c\in\F_q$. A function $f$ with $f(z+w)=f(z)+f(w)$ and $f(cz)=cf(z)$ for all $c\in\F_q$ is called \emph{$\F_q$-linear}.

\section{Carlitz factorials}

The exponential series divides $z^n$ by $n!$. Carlitz divides $z^{q^j}$ by the following polynomials.

\begin{definition}
The \emph{Carlitz factorials} $D_j\in\F_q[\theta]$ are defined by $D_0=1$ and
\begin{equation*}
 D_j=\bigl(\theta^{q^j}-\theta\bigr)D_{j-1}^q\qquad\text{for }j\geq1.
\end{equation*}
\end{definition}

The rule resembles $n!=n\cdot(n-1)!$. For $q=2$ the first ones are
\begin{equation*}
 D_1=\theta^2+\theta,\qquad D_2=(\theta^4+\theta)(\theta^2+\theta)^2=\theta^8+\theta^6+\theta^5+\theta^3.
\end{equation*}
Carlitz showed that $D_j$ is the product of all monic polynomials of degree $j$ in $\F_q[\theta]$ \cite{carlitz1935}. For $q=2$ and $j=1$ these are $\theta$ and $\theta+1$, whose product is $\theta^2+\theta=D_1$. For $j=2$ they are $\theta^2$, $\theta^2+1$, $\theta^2+\theta$ and $\theta^2+\theta+1$, and multiplying them out gives $D_2$. We will not need this description, only the size of $D_j$.

\begin{lemma}\label{lem:Dj-size}
For every $j\geq0$ we have $|D_j|=q^{jq^j}$.
\end{lemma}

\begin{proof}
For $j=0$ both sides are $1$. For $j\geq1$, the polynomial $\theta^{q^j}-\theta$ has degree $q^j$, so its size is $q^{q^j}$. If the statement holds for $j-1$, then
\begin{equation*}
 |D_j|=q^{q^j}\cdot|D_{j-1}|^q=q^{q^j}\cdot q^{(j-1)q^{j-1}\cdot q}=q^{q^j+(j-1)q^j}=q^{jq^j}.
\end{equation*}
So the statement holds for every $j$ by induction.
\end{proof}

\section{The Carlitz exponential}

\begin{definition}
The \emph{Carlitz exponential} is the function on $\C_\infty$ defined by
\begin{equation*}
 e_C(z)=\sum_{j\geq0}\frac{z^{q^j}}{D_j}=z+\frac{z^q}{\theta^q-\theta}+\frac{z^{q^2}}{(\theta^{q^2}-\theta)(\theta^q-\theta)^q}+\cdots.
\end{equation*}
\end{definition}

Convergence is much easier to see than for the classical exponential. By Lemma~\ref{lem:Dj-size}, the $j$-th term has size
\begin{equation*}
 \Bigl|\frac{z^{q^j}}{D_j}\Bigr|=\frac{|z|^{q^j}}{q^{jq^j}}=\Bigl(\frac{|z|}{q^j}\Bigr)^{q^j}.
\end{equation*}
Once $q^j$ is larger than $|z|$, the number in brackets is less than $1$, and raising it to the large power $q^j$ makes it tend to $0$. By Theorem~\ref{thm:series}, which also holds in $\C_\infty$ as explained in the fourth chapter, the series converges for every $z\in\C_\infty$. Figure~\ref{fig:terms} compares the sizes of the terms of $e^z$ and of $e_C(z)$. The terms of $e_C(z)$ first grow, like those of $e^z$, but once $q^j$ exceeds $|z|$ they collapse much faster.

\begin{figure}[ht]
\centering
\includegraphics{figures/terms.pdf}
\caption{Sizes of the terms of $e^z$ and of $e_C(z)$ for $|z|=32$ and $q=2$, on a logarithmic scale. Only the exponents $n=2^j$ occur in $e_C$.}\label{fig:terms}
\end{figure}

\begin{theorem}\label{thm:carlitz-properties}
The Carlitz exponential is $\F_q$-linear, and for every $z\in\C_\infty$
\begin{equation*}
 e_C(\theta z)=\theta\,e_C(z)+e_C(z)^q.
\end{equation*}
\end{theorem}

\begin{proof}
Each term $z^{q^j}/D_j$ is $\F_q$-linear, by Theorem~\ref{thm:frobenius} and Lemma~\ref{lem:fermat}. A sum of $\F_q$-linear functions is $\F_q$-linear, and so is a limit of such sums. This proves the first statement.

For the second, we compare the coefficients of $z^{q^j}$ on both sides. Raising a convergent series to the power $q$ can be done term by term, as in the proof of Theorem~\ref{thm:mahler}, so
\begin{equation*}
 e_C(z)^q=\sum_{j\geq0}\frac{z^{q^{j+1}}}{D_j^q}=\sum_{j\geq1}\frac{z^{q^j}}{D_{j-1}^q}.
\end{equation*}
For $j=0$, the coefficient of $z$ is $\theta$ on both sides. For $j\geq1$, the coefficient on the left is $\theta^{q^j}/D_j$, and the coefficient on the right is $\theta/D_j+1/D_{j-1}^q$. These agree, because
\begin{equation*}
 \frac{\theta^{q^j}}{D_j}-\frac\theta{D_j}=\frac{\theta^{q^j}-\theta}{D_j}=\frac1{D_{j-1}^q}
\end{equation*}
by the definition of $D_j$.
\end{proof}

The proof shows that the Carlitz factorials are chosen exactly so that this equation holds. It is the twin of the classical identity $e^{2z}=(e^z)^2$. Multiplying the argument of $e^z$ by $2$ squares the value, and multiplying the argument of $e_C$ by $\theta$ replaces the value $x$ by $\theta x+x^q$. This rule is the starting point of the seventh chapter.

The value of $e_C$ at $1$ is
\begin{equation*}
 e_C(1)=\sum_{j\geq0}\frac1{D_j}=1+\frac1{\theta^q-\theta}+\frac1{(\theta^{q^2}-\theta)(\theta^q-\theta)^q}+\cdots,
\end{equation*}
the twin of $e=\sum1/n!$. It lies in $k_\infty$, and its expansion can be computed with the methods of the third chapter. For $q=2$ it begins
\begin{equation*}
 e_C(1)=1+\theta^{-2}+\theta^{-3}+\theta^{-4}+\theta^{-5}+\theta^{-6}+\theta^{-7}+\theta^{-9}+\theta^{-14}+\theta^{-16}+\cdots.
\end{equation*}

\section{The Carlitz period}

The classical exponential takes the value $1$ exactly on the periods $2\pi i\Z$, by Theorem~\ref{thm:exp-kernel}. Since $e_C$ turns addition into addition, the role of the value $1$ is now played by the value $0$. The following theorem is due to Carlitz \cite{carlitz1935}. Its proof needs more analysis in $\C_\infty$ than we have developed, and we refer to Goss \cite{goss1996} and Papikian \cite{papikian2023} for it.

\begin{theorem}\label{thm:carlitz-kernel}
Choose $\rho\in\C_\infty$ with $\rho^{q-1}=-\theta$, and let
\begin{equation*}
 \widetilde\pi=\theta\rho\prod_{h\geq1}\Bigl(1-\theta^{1-q^h}\Bigr)^{-1}.
\end{equation*}
Then $e_C(z)=0$ if and only if $z=a\widetilde\pi$ for some $a\in\F_q[\theta]$.
\end{theorem}

The infinite product converges in the same way as a series whose terms become small, because its factors approach $1$ quickly. The element $\widetilde\pi$ is called the \emph{Carlitz period}. A different choice of $\rho$ multiplies it by a nonzero element of $\F_q$. By $\F_q$-linearity,
\begin{equation*}
 e_C(z+a\widetilde\pi)=e_C(z)+e_C(a\widetilde\pi)=e_C(z)\qquad\text{for all }a\in\F_q[\theta],
\end{equation*}
which is the twin of $e^{z+2\pi in}=e^z$. The set $\F_q[\theta]\widetilde\pi$ of periods is the twin of $2\pi i\Z$, with $\F_q[\theta]$ in place of $\Z$.

\begin{example}
For $q=2$ we have $-\theta=\theta$, so $\rho=\theta$ and
\begin{equation*}
 \widetilde\pi=\theta^2\prod_{h\geq1}\Bigl(1+\theta^{1-2^h}\Bigr)^{-1}=\theta^2+\theta+1+\theta^{-4}+\theta^{-7}+\theta^{-10}+\theta^{-12}+\theta^{-13}+\cdots.
\end{equation*}
Substituting this expansion into the series for $e_C$ and computing to high precision gives $0$, as Theorem~\ref{thm:carlitz-kernel} predicts.
\end{example}

Figure~\ref{fig:barcodes} draws the first coefficients of $e_C(1)$ and $\widetilde\pi$ for $q=2$ next to the first binary digits of $e$ and $\pi$. The two pairs look alike, and in both columns nobody has found a pattern in them.

\begin{figure}[ht]
\centering
\includegraphics{figures/barcodes.pdf}
\caption{The first $96$ binary digits of $e$ and $\pi$ after the point, and the coefficients of $\theta^{-1},\ldots,\theta^{-96}$ in $e_C(1)$ and $\widetilde\pi$ for $q=2$. Black stripes are ones and white stripes are zeros.}\label{fig:barcodes}
\end{figure}

The period $2\pi i$ is not a real number, and in the same way $\widetilde\pi$ usually does not lie in $k_\infty$. Its size is $|\theta|\,|\rho|=q\cdot q^{1/(q-1)}=q^{q/(q-1)}$, since every factor of the product has size $1$ and $|\rho|^{q-1}=|\theta|=q$. For $q>2$ the exponent $q/(q-1)$ is not an integer, while every element of $k_\infty$ has a size $q^N$ with $N$ an integer. So $\widetilde\pi\notin k_\infty$ when $q>2$. For $q=2$ the example above shows that $\widetilde\pi$ does lie in $k_\infty$.

\section{Denis's conjecture}

Wade proved in 1941 that $\widetilde\pi$ and $e_C(1)$ are transcendental over $k$ \cite{wade1941}, the twins of the theorems of Lindemann and Hermite. The definitions of algebraic independence, linear independence and transcendence degree from the fifth chapter apply word for word with $k$ in place of $\Q$ and $\C_\infty$ in place of $\C$. In 1995 Denis proposed the twin of Schanuel's conjecture \cite{denis1995}. We state it in the form given by Pellarin \cite[Conjecture~2.1]{pellarin2017}. It has since been proved, so we state it as a theorem and keep its old name.

\begin{theorem}[{Denis's conjecture, Todorov \cite[Corollary~2]{todorov2026unified}}]\label{thm:denis}
If $u_1,\ldots,u_n\in\C_\infty$ are linearly independent over $k$, then
\begin{equation*}
 \operatorname{trdeg}_kk\bigl(u_1,\ldots,u_n,e_C(u_1),\ldots,e_C(u_n)\bigr)\geq n.
\end{equation*}
\end{theorem}

As in the classical case, the theorem contains the algebraic independence of the two basic constants. Take $n=2$, $u_1=1$ and $u_2=\widetilde\pi$. These are linearly independent over $k$, because $\widetilde\pi$ is transcendental and therefore does not lie in $k$. Since $e_C(\widetilde\pi)=0$, the theorem gives
\begin{equation*}
 \operatorname{trdeg}_kk\bigl(1,\widetilde\pi,e_C(1),0\bigr)\geq2,
\end{equation*}
so $e_C(1)$ and $\widetilde\pi$ are algebraically independent over $k$. This derivation is shorter than its classical twin in the fifth chapter, because the period appears directly as an argument and no factor $i$ has to be removed.

Denis himself proved that $e_C(1)$ and $\widetilde\pi$ are algebraically independent when $q\geq3$ \cite[Corollary~2(a)]{denis1995}. His proof uses two different nonzero elements of $\F_q$, which do not exist when $q=2$. Thiery proved the twin of the Lindemann-Weierstrass theorem, which is the case of the conjecture where all $u_j$ are algebraic over $k$ \cite{thiery1995}.

In 2026, Todorov proved that $e_C(1)$ and $\widetilde\pi$ are algebraically independent for every $q$, including $q=2$ \cite{todorov2026factorial}. The proof studies a larger family of series, called Carlitz factorial series. In such a series, each term $1/D_h$ of $e_C(1)$ is multiplied by a power $\alpha^{q^h}$ of an algebraic element $\alpha$ and by the value of a rational function $R$ at $\theta^{q^h}$,
\begin{equation*}
 \sum_{h}\frac{\alpha^{q^h}R\bigl(\theta^{q^h}\bigr)}{D_h}.
\end{equation*}
For $\alpha=1$ and $R=1$ this is $e_C(1)$. The first main result is a criterion that decides whether finitely many such series are algebraically independent, by a question of linear algebra about sequences built from $\alpha$ and $R$. The second is that $\widetilde\pi$ is transcendental over the field generated by all Carlitz factorial series. Together they give the algebraic independence of $e_C(1)$ and $\widetilde\pi$, and more generally of $\widetilde\pi$ and the values $e_C(\alpha_1),\ldots,e_C(\alpha_t)$ at algebraic arguments that are linearly independent over $k$. In the same year, Baker proposed a proof of Denis's conjecture for arbitrary arguments \cite[Theorem~1]{baker2026frobenius}. Todorov then proved it together with a stronger form involving derivatives, as a special case of a more general theorem \cite{todorov2026unified}. We return to these results in a later chapter.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
$n!=n\cdot(n-1)!$ & $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$\\
$e^z=\sum z^n/n!$ & $e_C(z)=\sum z^{q^j}/D_j$\\
$e^{z+w}=e^ze^w$ & $e_C(z+w)=e_C(z)+e_C(w)$\\
$e^{2z}=(e^z)^2$ & $e_C(\theta z)=\theta e_C(z)+e_C(z)^q$\\
$e=\sum1/n!$ & $e_C(1)=\sum1/D_j$\\
periods $2\pi i\Z$, where $e^z=1$ & periods $\F_q[\theta]\widetilde\pi$, where $e_C(z)=0$\\
Schanuel's conjecture & Denis's conjecture\\
$e$ and $\pi$ algebraically independent & $e_C(1)$ and $\widetilde\pi$ algebraically independent\\
\end{twintable}

%% file: chapters/07-drinfeld.tex
\chapter{Drinfeld modules}\label{ch:drinfeld}

The sixth chapter ended with the equation $e_C(\theta z)=\theta e_C(z)+e_C(z)^q$. It says that multiplying the argument of the Carlitz exponential by $\theta$ has the same effect as applying the polynomial $\theta x+x^q$ to its value. In this chapter we take this observation seriously. It gives a new way of multiplying elements of $\C_\infty$ by polynomials, called the Carlitz module. Allowing more general polynomials in place of $\theta x+x^q$ leads to Drinfeld modules, the central objects of the later chapters.

\section{Multiplying through the exponential}

We start in the left column. For every integer $n$, Theorem~\ref{thm:exp-add} gives
\begin{equation*}
 e^{nz}=\bigl(e^z\bigr)^n.
\end{equation*}
So multiplying the argument by $n$ corresponds to raising the value to the $n$-th power. The values of the exponential are the nonzero complex numbers, and on them the rule $x\mapsto x^n$ plays the role of multiplication by $n$.

The numbers $x$ with $x^n=1$ are the \emph{$n$-th roots of unity}. Since $e^z=1$ exactly when $z\in2\pi i\Z$, they are the values
\begin{equation*}
 e^{2\pi im/n},\qquad m=0,1,\ldots,n-1,
\end{equation*}
which are $n$ equally spaced points on the unit circle. In other words, the roots of unity are the values of the exponential at the fractions $m/n$ of the period $2\pi i$.

\section{The Carlitz module}

In the right column, the role of $n$ is played by a polynomial. From now on we need two copies of the polynomials over $\F_q$, playing different roles. The polynomials that act on $\C_\infty$ are written in a new variable $T$, and form the set $\F_q[T]$. For $a\in\F_q[T]$ we write $a(\theta)$ for the element of $\F_q[\theta]\subseteq\C_\infty$ obtained by replacing $T$ with $\theta$. This is the convention of the research papers, and the difference between $T$ and $\theta$ will become important in later chapters.

\begin{definition}
The \emph{Carlitz module} assigns to every $a\in\F_q[T]$ a polynomial $C_a(x)$ as follows. We set
\begin{equation*}
 C_T(x)=\theta x+x^q,
\end{equation*}
and for $a=c_0+c_1T+\cdots+c_mT^m$ with $c_j\in\F_q$ we set
\begin{equation*}
 C_a(x)=c_0x+c_1C_T(x)+c_2C_T\bigl(C_T(x)\bigr)+\cdots+c_mC_T\bigl(\cdots C_T(x)\cdots\bigr),
\end{equation*}
where the last term applies $C_T$ exactly $m$ times.
\end{definition}

For example,
\begin{equation*}
 C_{T^2}(x)=\theta(\theta x+x^q)+(\theta x+x^q)^q=\theta^2x+(\theta+\theta^q)x^q+x^{q^2}.
\end{equation*}
Each $C_a$ is an $\F_q$-linear polynomial, a sum of terms $bx^{q^j}$. Its term of lowest degree is $a(\theta)x$, and its degree is $q^{\deg a}$. Because $C_T$ is $\F_q$-linear, one checks from the definition that
\begin{equation*}
 C_{a+b}(x)=C_a(x)+C_b(x)\qquad\text{and}\qquad C_{ab}(x)=C_a\bigl(C_b(x)\bigr)
\end{equation*}
for all $a,b\in\F_q[T]$. So the rule $x\mapsto C_a(x)$ behaves like multiplication by $a$. It is a new way of multiplying elements of $\C_\infty$ by polynomials, and the Carlitz exponential translates it into ordinary multiplication.

\begin{theorem}\label{thm:carlitz-module}
For every $a\in\F_q[T]$ and every $z\in\C_\infty$,
\begin{equation*}
 e_C\bigl(a(\theta)z\bigr)=C_a\bigl(e_C(z)\bigr).
\end{equation*}
\end{theorem}

\begin{proof}
We show that the set of $a$ for which the identity holds contains the constants and $T$, and that it is closed under sums and products. Every polynomial in $T$ is built from constants and $T$ by sums and products, so this proves the theorem. For a constant $a=c\in\F_q$ the identity reads $e_C(cz)=c\,e_C(z)$, which is $\F_q$-linearity. For $a=T$ it is Theorem~\ref{thm:carlitz-properties}. If the identity holds for $a$ and $b$, then by $\F_q$-linearity
\begin{equation*}
 e_C\bigl((a+b)(\theta)z\bigr)=e_C\bigl(a(\theta)z\bigr)+e_C\bigl(b(\theta)z\bigr)=C_a\bigl(e_C(z)\bigr)+C_b\bigl(e_C(z)\bigr)=C_{a+b}\bigl(e_C(z)\bigr),
\end{equation*}
and
\begin{equation*}
 e_C\bigl((ab)(\theta)z\bigr)=e_C\bigl(a(\theta)\cdot b(\theta)z\bigr)=C_a\Bigl(e_C\bigl(b(\theta)z\bigr)\Bigr)=C_a\Bigl(C_b\bigl(e_C(z)\bigr)\Bigr)=C_{ab}\bigl(e_C(z)\bigr).\qedhere
\end{equation*}
\end{proof}

This is the twin of $e^{nz}=(e^z)^n$. The Carlitz module is to $e_C$ what the rule $x\mapsto x^n$ on nonzero complex numbers is to $e^z$.

\section{Torsion}

The twins of the roots of unity are the roots of the polynomials $C_a$. They are values of $e_C$ at fractions of the period, as in the classical case.

\begin{theorem}\label{thm:carlitz-torsion}
Let $a\in\F_q[T]$ be nonzero of degree $d$. Then the roots of $C_a(x)$ in $\C_\infty$ are the $q^d$ different elements
\begin{equation*}
 e_C\Bigl(\frac{b(\theta)}{a(\theta)}\,\widetilde\pi\Bigr),\qquad b\in\F_q[T],\ \deg b<d.
\end{equation*}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:carlitz-module}, applying $C_a$ to such an element gives $e_C(b(\theta)\widetilde\pi)$, which is $0$ by Theorem~\ref{thm:carlitz-kernel}. So these elements are roots of $C_a$. There are $q^d$ polynomials $b$ of degree less than $d$. If two of them, $b$ and $b'$, gave the same element, then by $\F_q$-linearity $e_C\bigl((b-b')(\theta)\widetilde\pi/a(\theta)\bigr)=0$. By Theorem~\ref{thm:carlitz-kernel} this means $(b-b')(\theta)=c(\theta)a(\theta)$ for some $c\in\F_q[T]$. Comparing degrees, $\deg(b-b')<d=\deg a$ forces $c=0$, so $b=b'$. Hence we have found $q^d$ different roots. The polynomial $C_a$ has degree $q^d$, so by Lemma~\ref{lem:roots} it has no other roots.
\end{proof}

\begin{example}
For $a=T$ the polynomial is $C_T(x)=\theta x+x^q=x(\theta+x^{q-1})$. Its roots are $0$ and the $q-1$ elements $x$ with $x^{q-1}=-\theta$. These are exactly the possible choices of $\rho$ in the formula for $\widetilde\pi$ in Theorem~\ref{thm:carlitz-kernel}. By Theorem~\ref{thm:carlitz-torsion} they are the values $e_C(c\,\widetilde\pi/\theta)$ with $c\in\F_q$ nonzero. For $q=2$, computing with the expansion of $\widetilde\pi$ from the sixth chapter gives $e_C(\widetilde\pi/\theta)=\theta$, the only nonzero root of $\theta x+x^2$.
\end{example}

\section{Drinfeld modules}

The Carlitz module is defined by the single polynomial $C_T(x)=\theta x+x^q$. Drinfeld allowed any $\F_q$-linear polynomial whose lowest term is $\theta x$ \cite{drinfeld1974}.

\begin{definition}
Let $r\geq1$ be an integer. A \emph{Drinfeld module} of rank $r$ is given by a polynomial
\begin{equation*}
 \phi_T(x)=\theta x+\kappa_1x^q+\kappa_2x^{q^2}+\cdots+\kappa_rx^{q^r},
\end{equation*}
with coefficients $\kappa_1,\ldots,\kappa_r\in\C_\infty$ and $\kappa_r\neq0$. For $a=c_0+c_1T+\cdots+c_mT^m$ in $\F_q[T]$ we define $\phi_a(x)$ from $\phi_T$ in the same way as $C_a$ was defined from $C_T$.
\end{definition}

The rules $\phi_{a+b}=\phi_a+\phi_b$ and $\phi_{ab}(x)=\phi_a(\phi_b(x))$ hold as for the Carlitz module. The Carlitz module is the Drinfeld module of rank $1$ with $\kappa_1=1$. Another example is the polynomial $\theta x+x^{q^2}$, which defines a Drinfeld module of rank $2$ with $\kappa_1=0$ and $\kappa_2=1$. In transcendence questions one takes the coefficients $\kappa_j$ in $\overline k$, so that the module itself is described by algebraic data.

Every Drinfeld module has its own exponential function, which translates its multiplication into ordinary multiplication.

\begin{theorem}\label{thm:drinfeld-exp-coefficients}
Let $\phi$ be a Drinfeld module of rank $r$. There is exactly one series
\begin{equation*}
 e_\phi(z)=\sum_{n\geq0}c_nz^{q^n}\qquad\text{with }c_0=1
\end{equation*}
such that $e_\phi(\theta z)=\phi_T\bigl(e_\phi(z)\bigr)$. Its coefficients are given by
\begin{equation*}
 c_n=\frac1{\theta^{q^n}-\theta}\sum_{i=1}^{\min(n,r)}\kappa_i\,c_{n-i}^{q^i}\qquad\text{for }n\geq1.
\end{equation*}
\end{theorem}

\begin{proof}
We compare the coefficients of $z^{q^n}$ on both sides of $e_\phi(\theta z)=\phi_T(e_\phi(z))$. On the left the coefficient is $\theta^{q^n}c_n$. On the right we have
\begin{equation*}
 \phi_T\bigl(e_\phi(z)\bigr)=\theta e_\phi(z)+\sum_{i=1}^r\kappa_ie_\phi(z)^{q^i},\qquad e_\phi(z)^{q^i}=\sum_{m\geq0}c_m^{q^i}z^{q^{m+i}},
\end{equation*}
so the coefficient is $\theta c_n+\sum_i\kappa_ic_{n-i}^{q^i}$, where the sum runs over $1\leq i\leq\min(n,r)$. For $n=0$ both sides give $\theta c_0$. For $n\geq1$ the equation $\theta^{q^n}c_n=\theta c_n+\sum_i\kappa_ic_{n-i}^{q^i}$ can be solved for $c_n$, since $\theta^{q^n}\neq\theta$, and the solution is the stated formula. So the coefficients are determined one after another, starting from $c_0=1$, and they define a series with the required property.
\end{proof}

For the Carlitz module the formula reads $c_n=c_{n-1}^q/(\theta^{q^n}-\theta)$, which gives $c_n=1/D_n$, and so $e_C$ is recovered. As in Theorem~\ref{thm:carlitz-module}, the defining equation extends to $e_\phi(a(\theta)z)=\phi_a(e_\phi(z))$ for every $a\in\F_q[T]$.

The next theorem, due to Drinfeld \cite{drinfeld1974}, describes the zeros of $e_\phi$. Its proof needs more analysis than we have developed, and we refer to Goss \cite{goss1996} and Papikian \cite{papikian2023}.

\begin{theorem}\label{thm:drinfeld-lattice}
Let $\phi$ be a Drinfeld module of rank $r$. The series $e_\phi$ converges on all of $\C_\infty$, it is $\F_q$-linear, and it takes every value in $\C_\infty$. There are elements $\omega_1,\ldots,\omega_r\in\C_\infty$, linearly independent over $k_\infty$, such that $e_\phi(z)=0$ exactly when
\begin{equation*}
 z=b_1(\theta)\omega_1+\cdots+b_r(\theta)\omega_r\qquad\text{for some }b_1,\ldots,b_r\in\F_q[T].
\end{equation*}
Conversely, for every choice of such $\omega_1,\ldots,\omega_r$ there is exactly one Drinfeld module of rank $r$ whose exponential vanishes exactly at these elements.
\end{theorem}

The set of zeros of $e_\phi$ is written $\Lambda_\phi$ and called the \emph{period lattice} of $\phi$. Its elements are the periods of $e_\phi$, since $e_\phi(z+\omega)=e_\phi(z)$ for every $\omega\in\Lambda_\phi$. The number $r$ of elements $\omega_j$ needed to build it is called its \emph{rank}. For the Carlitz module, $r=1$ and $\Lambda_C=\F_q[\theta]\widetilde\pi$.

\section{Lattices in the complex plane}

The period lattice has a classical twin. A \emph{lattice} in $\C$ is a set
\begin{equation*}
 \Lambda=\{m\omega_1+n\omega_2: m,n\in\Z\},
\end{equation*}
where $\omega_1,\omega_2\in\C$ are linearly independent over $\R$, which means that they do not lie on a common line through $0$. Such a lattice is built from two elements and has rank $2$. A set $\{m\omega:m\in\Z\}$ with $\omega\neq0$, such as $2\pi i\Z$, is a lattice of rank $1$. Figure~\ref{fig:lattice} shows an example of rank $2$. Weierstrass constructed for each lattice of rank $2$ a function $\wp$ with periods $\Lambda$, which becomes infinite exactly at the points of $\Lambda$. He showed that $z\mapsto(\wp(z),\wp'(z))$ maps the other points of $\C$ onto the points of a curve
\begin{equation*}
 y^2=4x^3-g_2x-g_3
\end{equation*}
with complex numbers $g_2$ and $g_3$ that depend on $\Lambda$. Such a curve is called an \emph{elliptic curve}. We state this without proof. In this picture, a lattice of rank $2$ in $\C$ gives an elliptic curve, in the same way as the lattice $2\pi i\Z$ of rank $1$ gives the nonzero complex numbers through $e^z$.

\begin{figure}[ht]
\centering
\includegraphics{figures/lattice.pdf}
\caption{A lattice in $\C$ spanned by $\omega_1$ and $\omega_2$. The shaded parallelogram is repeated by the lattice to cover the plane.}\label{fig:lattice}
\end{figure}

So Drinfeld modules of rank $1$ and $2$ are the twins of the nonzero complex numbers and of elliptic curves. In the left column there is nothing beyond rank $2$, because $\C$ is a plane. Any three complex numbers are linearly dependent over $\R$, so a lattice in $\C$ cannot have three independent generators. The field $\C_\infty$ is much larger than $k_\infty$. One can show that it contains any number of elements that are linearly independent over $k_\infty$, so Drinfeld modules exist in every rank $r$. This is one of the places where the right column is richer than the left.

\section{Endomorphisms}

Some lattices in $\C$ have extra symmetry. The lattice $\Z+\Z i$ of Gaussian integers is mapped to itself by multiplication by $i$, while most lattices are mapped to themselves only by multiplication by integers. A lattice with such extra multiplications is said to have \emph{complex multiplication}. The twin notion for Drinfeld modules is the following.

\begin{definition}
Let $\phi$ and $\psi$ be Drinfeld modules. A \emph{morphism} from $\phi$ to $\psi$ is an $\F_q$-linear polynomial $P(x)$ such that $P\bigl(\phi_T(x)\bigr)=\psi_T\bigl(P(x)\bigr)$. A morphism from $\phi$ to itself is an \emph{endomorphism} of $\phi$. The coefficient of $x$ in $P$ is written $dP$.
\end{definition}

Every $\phi_a$ is an endomorphism of $\phi$, since $\phi_a$ and $\phi_T$ commute. A morphism acts on exponentials by multiplying the argument by $dP$.

\begin{proposition}\label{prop:morphism-exp}
If $P$ is a morphism from $\phi$ to $\psi$, then $P\bigl(e_\phi(z)\bigr)=e_\psi\bigl(dP\cdot z\bigr)$. In particular, multiplication by $dP$ maps the periods of $\phi$ to periods of $\psi$.
\end{proposition}

\begin{proof}
Both sides are series of the form $\sum_nb_nz^{q^n}$ with $b_0=dP$. Both satisfy the equation $f(\theta z)=\psi_T(f(z))$. For the left side this follows from $P(\phi_T(x))=\psi_T(P(x))$ and $e_\phi(\theta z)=\phi_T(e_\phi(z))$, and for the right side it is the defining equation of $e_\psi$. The proof of Theorem~\ref{thm:drinfeld-exp-coefficients} shows that such a series is determined by $b_0$, because every later coefficient is computed from the earlier ones. So the two sides are equal. If $\omega$ is a period of $\phi$, then $e_\psi(dP\cdot\omega)=P(e_\phi(\omega))=P(0)=0$.
\end{proof}

\begin{example}
Consider the Drinfeld module $\phi_T(x)=\theta x+x^{q^2}$ of rank $2$, and let $c$ be an element of the field $\F_{q^2}$ with $q^2$ elements. By Lemma~\ref{lem:fermat} for $\F_{q^2}$, we have $c^{q^2}=c$, and so
\begin{equation*}
 c\,\phi_T(x)=c\theta x+cx^{q^2}=\theta(cx)+(cx)^{q^2}=\phi_T(cx).
\end{equation*}
So $P(x)=cx$ is an endomorphism of $\phi$, and Proposition~\ref{prop:morphism-exp} gives $e_\phi(cz)=c\,e_\phi(z)$. If $c\notin\F_q$, this endomorphism is not of the form $\phi_a$. The module $\phi$ is the Carlitz module of the larger field $\F_{q^2}$, viewed as a Drinfeld module over $\F_q[T]$, and in the research papers it is written $C^{(2)}$. More generally, for every $r\geq1$ the polynomial $\theta x+x^{q^r}$ defines a Drinfeld module of rank $r$, written $C^{(r)}$, whose exponential is written $e_r$. Its endomorphisms include multiplication by every element of $\F_{q^r}$.
\end{example}

The quotients $dP/dQ$ of the coefficients of endomorphisms $P$ and $Q$, with $dQ\neq0$, form a field $E_\phi$ containing $k$, called the \emph{endomorphism field} of $\phi$. One can show that the largest number of elements of $E_\phi$ that are linearly independent over $k$ is finite and divides the rank $r$. For the Carlitz module $E_C=k$, and for $C^{(r)}$ it is the field $\F_{q^r}(\theta)$.

Endomorphisms matter for transcendence because they create algebraic relations. In the example, $e_\phi(cz)=c\,e_\phi(z)$ for every $z$. If $u\neq0$, the arguments $u$ and $cu$ are linearly independent over $k$, since $c$ does not lie in $k$, but the values $e_\phi(u)$ and $e_\phi(cu)$ are tied by an algebraic relation. So a twin of Schanuel's conjecture for $\phi$ cannot count arguments that are independent over $k$. It must count arguments that are independent over the larger field $E_\phi$. The precise form of such statements is the subject of a later chapter.

\section{Why Drinfeld introduced them}

Drinfeld introduced these modules in 1974, under the name elliptic modules, to study the Langlands program over function fields \cite{drinfeld1974}. This program is a web of conjectures connecting the arithmetic of number systems such as $\Z$ and $\F_q[\theta]$ with symmetries in analysis. Using his modules, Drinfeld proved the first case of the Langlands correspondence over function fields, for two-by-two matrices, and he received the Fields Medal in 1990. Laurent Lafforgue extended this to matrices of every size, using objects that Drinfeld had introduced later, and he received the Fields Medal in 2002. Their use in transcendence theory, which is the use in these notes, came afterwards.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
$n!=n\cdot(n-1)!$ & $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$\\
$e^z=\sum z^n/n!$ & $e_C(z)=\sum z^{q^j}/D_j$\\
$e^{z+w}=e^ze^w$ & $e_C(z+w)=e_C(z)+e_C(w)$\\
$e^{nz}=(e^z)^n$ & $e_C(a(\theta)z)=C_a(e_C(z))$\\
$e=\sum1/n!$ & $e_C(1)=\sum1/D_j$\\
periods $2\pi i\Z$, where $e^z=1$ & periods $\F_q[\theta]\widetilde\pi$, where $e_C(z)=0$\\
roots of unity $e^{2\pi im/n}$ & roots of $C_a$, the values $e_C(b(\theta)\widetilde\pi/a(\theta))$\\
lattices in $\C$ of rank $1$ and $2$ & period lattices of every rank $r$\\
elliptic curves & Drinfeld modules of rank $2$\\
complex multiplication & endomorphism field $E_\phi$\\
Schanuel's conjecture & Denis's conjecture\\
$e$ and $\pi$ algebraically independent & $e_C(1)$ and $\widetilde\pi$ algebraically independent\\
\end{twintable}

%% file: chapters/08-derivatives.tex
\chapter{Derivatives}\label{ch:derivatives}

The elements of $k_\infty$ are expansions in powers of $\theta$, so they can be differentiated with respect to $\theta$. The real numbers have nothing comparable, since a decimal expansion is not a function of a variable that one could differentiate. This gives the right column a new kind of value with no twin in the left column. Denis proposed that derivatives of the Carlitz exponential are as independent as possible, and this strengthening of his conjecture is the subject of this chapter.

\section{Derivatives in positive characteristic}

The derivative with respect to $\theta$ is defined on powers by the familiar rule
\begin{equation*}
 \frac d{d\theta}\theta^m=m\,\theta^{m-1},
\end{equation*}
and on a Laurent series term by term. For example,
\begin{equation*}
 \frac d{d\theta}\bigl(\theta^q-\theta\bigr)=q\,\theta^{q-1}-1=-1,
\end{equation*}
because $q=0$ in characteristic $p$. With the usual rule for quotients this gives
\begin{equation*}
 \frac d{d\theta}\,\frac1{\theta^q-\theta}=\frac1{(\theta^q-\theta)^2}.
\end{equation*}

Repeated derivatives, however, lose all information in characteristic $p$. Differentiating $\theta^m$ exactly $p$ times gives
\begin{equation*}
 m(m-1)(m-2)\cdots(m-p+1)\,\theta^{m-p}.
\end{equation*}
Among any $p$ consecutive integers one is divisible by $p$, so the coefficient is $0$ in characteristic $p$. Hence the $p$-th derivative of every Laurent series is $0$. For $p=2$ already the second derivative vanishes, as in $\frac{d^2}{d\theta^2}\theta^3=6\theta=0$.

\section{Hyperderivatives}

The remedy, found by Hasse \cite{hasse1936}, is to divide by the factorial before reducing modulo $p$. In characteristic $0$ the expression $\frac1{s!}\frac{d^s}{d\theta^s}\theta^m$ equals the binomial coefficient $\binom ms\theta^{m-s}$, and binomial coefficients are integers. So they make sense in every characteristic.

\begin{definition}
For an integer $s\geq0$, the \emph{hyperderivative} of order $s$ is defined on powers of $\theta$ by
\begin{equation*}
 \partial^{[s]}\theta^m=\binom ms\theta^{m-s},\qquad m\in\Z,
\end{equation*}
and on Laurent series term by term. Here $\binom ms=m(m-1)\cdots(m-s+1)/s!$, which is an integer also when $m$ is negative, and it is read as an element of $\F_p\subseteq\F_q$.
\end{definition}

For $p=2$ we now get $\partial^{[2]}\theta^3=\binom32\theta=3\theta=\theta$, which is not zero. For orders $s<p$ the factorial $s!$ is not divisible by $p$, so $\partial^{[s]}$ is the ordinary $s$-th derivative divided by the nonzero constant $s!$. In particular $\partial^{[1]}$ is the ordinary derivative.

There is a cleaner way to think of hyperderivatives. For a polynomial $f$ in $\theta$, we substitute $\theta+w$ for $\theta$, where $w$ is a new variable, and expand in powers of $w$. The binomial theorem gives $(\theta+w)^m=\sum_s\binom ms\theta^{m-s}w^s$, and therefore
\begin{equation*}
 f(\theta+w)=\sum_{s\geq0}\bigl(\partial^{[s]}f\bigr)\,w^s.
\end{equation*}
So the hyperderivatives of $f$ are the coefficients of its expansion around $\theta$. The same holds for rational functions and Laurent series, where the expansion in powers of $w$ is computed with the geometric series. This description gives the rule for products at once.

\begin{proposition}\label{prop:leibniz}
For Laurent series $f$ and $g$ and every $s\geq0$,
\begin{equation*}
 \partial^{[s]}(fg)=\sum_{i+j=s}\partial^{[i]}f\cdot\partial^{[j]}g.
\end{equation*}
\end{proposition}

\begin{proof}
The expansion of $(fg)(\theta+w)=f(\theta+w)\,g(\theta+w)$ is the product of the expansions of $f(\theta+w)$ and $g(\theta+w)$. Comparing the coefficients of $w^s$ on both sides gives the formula.
\end{proof}

For $s=1$ this is the familiar rule $(fg)'=f'g+fg'$. Hyperderivatives also never increase the size. A term $\theta^m$ becomes a multiple of $\theta^{m-s}$, so the leading power can only go down, and
\begin{equation}\label{eq:hyper-size}
 \bigl|\partial^{[s]}x\bigr|\leq q^{-s}|x|\qquad\text{for every }x\in k_\infty.
\end{equation}

\section{Derivatives of the Carlitz exponential}

The coefficients $1/D_j$ of the Carlitz exponential are elements of $k$, so they can be differentiated.

\begin{definition}
For an integer $a\geq0$, the \emph{coefficient hyperderivative} of order $a$ of the Carlitz exponential is
\begin{equation*}
 e_C^{[a]}(z)=\sum_{j\geq0}\partial^{[a]}\Bigl(\frac1{D_j}\Bigr)z^{q^j}.
\end{equation*}
\end{definition}

So $e_C^{[0]}=e_C$, and $e_C^{[a]}$ is obtained by differentiating the coefficients of $e_C$ while keeping the argument fixed. By \eqref{eq:hyper-size}, each coefficient of $e_C^{[a]}$ is at most as large as the corresponding coefficient $1/D_j$ of $e_C$. So the terms of $e_C^{[a]}(z)$ become small whenever those of $e_C(z)$ do, and $e_C^{[a]}$ converges on all of $\C_\infty$. Each $e_C^{[a]}$ is $\F_q$-linear, for the same reason as $e_C$.

\begin{example}
The derivative of the first factorial is $\partial^{[1]}D_1=\frac d{d\theta}(\theta^q-\theta)=-1$, as we computed above. The value
\begin{equation*}
 e_C^{[1]}(1)=\sum_{j\geq0}\partial^{[1]}\Bigl(\frac1{D_j}\Bigr)=\frac1{(\theta^q-\theta)^2}+\cdots
\end{equation*}
has, for $q=2$, the expansion
\begin{equation*}
 e_C^{[1]}(1)=\theta^{-4}+\theta^{-6}+\theta^{-8}+\theta^{-10}+\theta^{-18}+\theta^{-20}+\theta^{-22}+\cdots.
\end{equation*}
\end{example}

\section{Denis's conjecture with derivatives}

Denis proposed that the derivatives of the Carlitz exponential satisfy no algebraic relations beyond those that are forced \cite{denis1995}. In the form given by Pellarin \cite[Conjecture~2.2]{pellarin2017}, the statement is the following. Like Denis's conjecture, it has since been proved.

\begin{theorem}[{Denis's conjecture with derivatives, Todorov \cite[Corollary~2]{todorov2026unified}}]\label{thm:denis-der}
Let $N\geq0$. If $u_1,\ldots,u_n\in\C_\infty$ are linearly independent over $k$, then
\begin{equation*}
 \operatorname{trdeg}_kk\bigl(u_i,\ e_C^{[a]}(u_i):1\leq i\leq n,\ 0\leq a\leq N\bigr)\geq(N+1)n.
\end{equation*}
\end{theorem}

Each argument $u_i$ now produces $N+1$ values $e_C(u_i),e_C^{[1]}(u_i),\ldots,e_C^{[N]}(u_i)$, and the theorem says that each argument contributes $N+1$ to the transcendence degree. For $N=0$ it is Theorem~\ref{thm:denis}. Denis stated the conjecture for $N=p-1$, the orders for which hyperderivatives are ordinary derivatives up to a constant, and the theorem holds for every $N$. Taking $n=1$ and $u_1=1$, the theorem shows that the values
\begin{equation*}
 e_C(1),\ e_C^{[1]}(1),\ \ldots,\ e_C^{[N]}(1)
\end{equation*}
are algebraically independent over $k$.

These statements have no twin in the left column, because $e$ and $\pi$ cannot be differentiated. They describe a structure that exists only in positive characteristic. Several cases were known. Hyperderivatives also make sense for $\widetilde\pi$, even when it does not lie in $k_\infty$. One can show that they extend in exactly one way to the roots of polynomials with coefficients in $k_\infty$ that have no repeated roots, and $\rho$ and $\widetilde\pi$ are of this kind. Maurischat proved in 2022 that $\widetilde\pi$ and all its hyperderivatives are algebraically independent \cite[Theorem~0.1]{maurischat2022}. Todorov proved the conjecture for every $N$ when the arguments are algebraic over $k$, even with $\widetilde\pi$ added to the field \cite{todorov2026factorial}. The method is the one described in the sixth chapter, because the values $e_C^{[a]}(\alpha)$ are themselves Carlitz factorial series. The conjecture for every $N$ and arbitrary arguments was later proved by Todorov as a special case of the general theorem mentioned in the sixth chapter \cite{todorov2026unified}. That theorem also allows Drinfeld modules of every rank and families of arguments, and we state it in the tenth chapter.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
$n!=n\cdot(n-1)!$ & $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$\\
$e^z=\sum z^n/n!$ & $e_C(z)=\sum z^{q^j}/D_j$\\
$e^{z+w}=e^ze^w$ & $e_C(z+w)=e_C(z)+e_C(w)$\\
$e^{nz}=(e^z)^n$ & $e_C(a(\theta)z)=C_a(e_C(z))$\\
$e=\sum1/n!$ & $e_C(1)=\sum1/D_j$\\
periods $2\pi i\Z$, where $e^z=1$ & periods $\F_q[\theta]\widetilde\pi$, where $e_C(z)=0$\\
roots of unity $e^{2\pi im/n}$ & roots of $C_a$, the values $e_C(b(\theta)\widetilde\pi/a(\theta))$\\
lattices in $\C$ of rank $1$ and $2$ & period lattices of every rank $r$\\
elliptic curves & Drinfeld modules of rank $2$\\
complex multiplication & endomorphism field $E_\phi$\\
numbers cannot be differentiated & hyperderivatives $\partial^{[s]}$ in $\theta$\\
Schanuel's conjecture & Denis's conjecture, also with derivatives\\
$e$ and $\pi$ algebraically independent & $e_C(1)$ and $\widetilde\pi$ algebraically independent\\
\end{twintable}

%% file: chapters/09-ax.tex
\chapter{Functions in place of numbers}\label{ch:ax}

Schanuel's conjecture is a statement about numbers, and it resisted proof for sixty years. In 1971 Ax proved a version of it in which the numbers are replaced by power series \cite{ax1971}. Power series are functions of a variable, and this extra structure makes the problem accessible. This chapter explains Ax's theorem, why functions are easier than numbers, and why Ax's method breaks down for the Carlitz exponential. It ends with the twin of Ax's theorem in the right column.

\section{Power series}

A \emph{formal power series} in a variable $t$ with complex coefficients is an expression
\begin{equation*}
 f=a_0+a_1t+a_2t^2+\cdots,\qquad a_j\in\C,
\end{equation*}
which may go on forever. We do not substitute numbers for $t$, so no question of convergence arises. Power series are added and multiplied like polynomials, and each coefficient of a product is a finite sum. We write $\C[[t]]$ for the set of formal power series. A power series \emph{without constant term} is one with $a_0=0$, and these form the set $t\C[[t]]$.

If $f$ has no constant term, then $f^n$ has no terms below $t^n$. So in the series
\begin{equation*}
 e^f=1+f+\frac{f^2}2+\frac{f^3}6+\cdots,
\end{equation*}
each power of $t$ receives contributions from only finitely many terms, and $e^f$ is again a formal power series. For example, $e^t=\sum_nt^n/n!$. Power series can also be divided, as long as the result is allowed to start with finitely many negative powers of $t$, exactly as for the Laurent series of the third chapter. So they live in a field, and the notions of algebraic relations and transcendence degree from the fifth chapter apply. The difference is that the coefficients of the polynomial relations are now complex numbers, so we count transcendence degree over $\C$ instead of over $\Q$.

Power series can be differentiated term by term with respect to $t$, and the usual rules hold. In particular $\frac d{dt}e^f=f'e^f$, as one checks from the series. This is the tool that makes functions easier than numbers.

\begin{theorem}\label{thm:t-exp-t}
The power series $t$ and $e^t$ are algebraically independent over $\C$.
\end{theorem}

\begin{proof}
Suppose there is an algebraic relation. Among all relations $P(t,e^t)=0$, where $P$ is a nonzero polynomial in two variables, choose one in which the degree $d$ in the second variable is as small as possible. Then $d\geq1$, since a nonzero polynomial in $t$ alone is not zero. We collect the terms by powers of the second variable and divide by the coefficient of the highest power. This gives a relation
\begin{equation*}
 e^{dt}+a_{d-1}e^{(d-1)t}+\cdots+a_1e^t+a_0=0,
\end{equation*}
where $a_0,\ldots,a_{d-1}$ are rational functions of $t$, that is, quotients of polynomials. We differentiate it. Since $\frac d{dt}\bigl(a_je^{jt}\bigr)=(a_j'+ja_j)e^{jt}$, we get
\begin{equation*}
 d\,e^{dt}+\sum_{j<d}\bigl(a_j'+ja_j\bigr)e^{jt}=0.
\end{equation*}
Subtracting $d$ times the original relation removes the term $e^{dt}$ and leaves
\begin{equation*}
 \sum_{j<d}\bigl(a_j'-(d-j)a_j\bigr)e^{jt}=0.
\end{equation*}
This relation has degree less than $d$ in $e^t$. After multiplying it by a common denominator of its coefficients, it becomes a relation $P(t,e^t)=0$ of the same kind, so by the choice of $d$ all its coefficients vanish, and $a_j'=(d-j)a_j$ for every $j<d$. Now write a nonzero $a_j$ as $g/h$ with polynomials $g$ and $h$. The equation $a_j'=(d-j)a_j$ becomes $g'h-gh'=(d-j)gh$. The left side has degree less than $\deg g+\deg h$, while the right side has degree exactly $\deg g+\deg h$, because $d-j$ is a nonzero number. This is impossible, so every $a_j$ is zero. The relation then reads $e^{dt}=0$, which is false.
\end{proof}

The proof used differentiation in an essential way. Differentiating a relation produces a new relation of lower degree. There is nothing to differentiate in a single number such as $e$, and this is why the twin statement for numbers, that $e$ is transcendental, needed a different and harder proof.

\section{Ax's theorem}

\begin{theorem}[{Ax \cite{ax1971}}]\label{thm:ax}
If $f_1,\ldots,f_n\in t\C[[t]]$ are linearly independent over $\Q$, then
\begin{equation*}
 \operatorname{trdeg}_\C\C\bigl(f_1,\ldots,f_n,e^{f_1},\ldots,e^{f_n}\bigr)\geq n+1.
\end{equation*}
\end{theorem}

The bound is one more than in Schanuel's conjecture. The reason is that the power series $f_j$ are not single points. As $t$ varies, the tuple $(f_1,\ldots,f_n)$ traces out a curve, which is a family of points of dimension one, and this dimension adds one to the count. A single tuple of numbers is a family of dimension zero.

\begin{example}
For $n=1$ and $f_1=t$ the theorem gives $\operatorname{trdeg}_\C\C(t,e^t)\geq2$, which is Theorem~\ref{thm:t-exp-t}. For $n=2$, $f_1=t$ and $f_2=t^2$, it gives $\operatorname{trdeg}_\C\C(t,t^2,e^t,e^{t^2})\geq3$. Since $t^2$ is a polynomial in $t$, this says that $t$, $e^t$ and $e^{t^2}$ are algebraically independent over $\C$.
\end{example}

As in Schanuel's conjecture, linear independence cannot be dropped. For $f_1=t$ and $f_2=2t$ we have $e^{f_2}=(e^{f_1})^2$, and the transcendence degree is only $2$.

Ax also proved the version for power series in several variables $t_1,\ldots,t_m$. There the number $1$ is replaced by the dimension $h$ of the family of points $(f_1,\ldots,f_n)$, which is the number of independent directions in which the tuple moves. For instance, $f_1=t_1$, $f_2=t_2$ and $f_3=t_1t_2$ move in two independent directions, so $h=2$, and the bound becomes $3+2=5$. Since $t_1t_2$ is the product of $t_1$ and $t_2$, the six functions generate the same field as the five functions $t_1,t_2,e^{t_1},e^{t_2},e^{t_1t_2}$. So these five are algebraically independent.

Ax's theorem has a geometric meaning. Think of the points $(z_1,\ldots,z_n,e^{z_1},\ldots,e^{z_n})$, where $z_1,\ldots,z_n$ are complex numbers, as the graph of the exponential function. Ax's theorem says that an algebraic variety, a set defined by polynomial equations, can meet this graph in an unexpectedly large set only for a structural reason, namely along a set defined by linear equations $c_1z_1+\cdots+c_nz_n=0$ with rational coefficients $c_j$. Statements of this kind are now called \emph{Ax-Schanuel theorems}. They have been proved for many other functions in characteristic $0$, and they are the main tool in the questions of the eleventh chapter.

\section{Why the Carlitz exponential is different}

Let $\Omega$ be an algebraically closed field that contains $k=\F_q(\theta)$, for example $\C_\infty$. The coefficients $1/D_j$ of the Carlitz exponential lie in $k$, so for a power series $x$ without constant term with coefficients in $\Omega$, the series
\begin{equation*}
 e_C(x)=\sum_{j\geq0}\frac{x^{q^j}}{D_j}
\end{equation*}
is again a power series, for the same reason as $e^f$ above. The twin of Ax's theorem would bound the transcendence degree of $\Omega(x_1,\ldots,x_n,e_C(x_1),\ldots,e_C(x_n))$ over $\Omega$.

Ax's method does not work here. It rests on differentiation, and differentiation sees almost nothing of the Carlitz exponential. The derivative of $z^{q^j}$ is $q^jz^{q^j-1}=0$ for $j\geq1$, so
\begin{equation*}
 \frac d{dz}e_C(z)=1.
\end{equation*}
More generally, the derivative of any $p$-th power is $p\,y^{p-1}y'=0$, even when $y$ is not constant. In the proof of Theorem~\ref{thm:t-exp-t}, differentiating the relation would destroy it instead of producing a smaller one.

Kowalski developed versions of Ax's theorem in positive characteristic and proved them for additive power series whose coefficients are constants \cite{kowalski2012}. The Carlitz exponential is not covered, because its coefficients involve $\theta$. Binyamini, Novikov and Saettone proved an Ax-Lindemann theorem, a weaker statement of the same kind, for products of two Drinfeld modules of equal rank \cite[Theorem~3.1]{bns2026pilazannier}.

\section{Ax-Schanuel for the Carlitz exponential}

The twin of Ax's theorem was proved in 2026 by Todorov \cite{todorov2026ax}, and for the Carlitz exponential itself it was obtained independently and concurrently by Baker \cite[Theorem~3.1]{baker2026quasiminimality}. In the following statement, the power series may depend on several variables, and $h$ denotes the dimension of the family they describe. In positive characteristic this dimension cannot be computed by derivatives. It has a purely algebraic definition, and we only use the intuition that it counts the independent directions of the family.

\begin{theorem}[{Todorov \cite[Theorem~1]{todorov2026ax}, Baker \cite[Theorem~3.1]{baker2026quasiminimality}}]\label{thm:carlitz-ax}
Let $\Omega$ be an algebraically closed field containing $k$, and let $x_1,\ldots,x_n$ be power series without constant term over $\Omega$ that describe a family of dimension $h$. If $x_1,\ldots,x_n$ are linearly independent over $k$, then
\begin{equation*}
 \operatorname{trdeg}_\Omega\Omega\bigl(x_1,\ldots,x_n,e_C(x_1),\ldots,e_C(x_n)\bigr)\geq n+h.
\end{equation*}
\end{theorem}

For a single variable and $x_1\neq0$, the family has dimension $h=1$ and the bound is $n+1$, as in Ax's theorem. Todorov's theorem is more general. It treats at once the Carlitz exponentials of the fields $\F_{q^r}(\theta)$ for several $r$, which are the exponentials of the Drinfeld modules $C^{(r)}$ of the seventh chapter, together with their hyperderivatives of every order. The independence of arguments for $C^{(r)}$ is then counted over the field $\F_{q^r}(\theta)$, which is its endomorphism field.

Since differentiation fails, the proof needs a new source of information. It combines a form of Ax's argument that works in characteristic $p$ with an arithmetic study of the coefficients $1/D_j$ modulo the irreducible polynomials of large degree, the twins of large prime numbers. Which irreducible polynomials can be used is decided by a function field version of Chebotarev's density theorem, a classical result about how primes are distributed.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
$n!=n\cdot(n-1)!$ & $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$\\
$e^z=\sum z^n/n!$ & $e_C(z)=\sum z^{q^j}/D_j$\\
$e^{z+w}=e^ze^w$ & $e_C(z+w)=e_C(z)+e_C(w)$\\
$e^{nz}=(e^z)^n$ & $e_C(a(\theta)z)=C_a(e_C(z))$\\
$e=\sum1/n!$ & $e_C(1)=\sum1/D_j$\\
periods $2\pi i\Z$, where $e^z=1$ & periods $\F_q[\theta]\widetilde\pi$, where $e_C(z)=0$\\
roots of unity $e^{2\pi im/n}$ & roots of $C_a$, the values $e_C(b(\theta)\widetilde\pi/a(\theta))$\\
lattices in $\C$ of rank $1$ and $2$ & period lattices of every rank $r$\\
elliptic curves & Drinfeld modules of rank $2$\\
complex multiplication & endomorphism field $E_\phi$\\
numbers cannot be differentiated & hyperderivatives $\partial^{[s]}$ in $\theta$\\
Schanuel's conjecture & Denis's conjecture, also with derivatives\\
$e$ and $\pi$ algebraically independent & $e_C(1)$ and $\widetilde\pi$ algebraically independent\\
$\frac d{dz}e^z=e^z$ & $\frac d{dz}e_C(z)=1$\\
Ax's theorem (1971) & Ax-Schanuel for $e_C$ (2026)\\
\end{twintable}

%% file: chapters/10-unified.tex
\chapter{One inequality for numbers and families}\label{ch:unified}

We have now met two kinds of statements. Schanuel's conjecture and Denis's conjecture are about numbers, and they give the bound $n$. Ax's theorem and its Carlitz twin are about families of power series, and they give the bound $n+h$, where $h$ is the dimension of the family. In this chapter we see that both kinds are instances of a single inequality. We state the version of it proved by Todorov for Drinfeld modules \cite{todorov2026unified}, derive some of its consequences, and describe the idea of its proof.

\section{Numbers as families of dimension zero}

A tuple of numbers $(z_1,\ldots,z_n)$ is a single point. It can be viewed as a family of dimension $h=0$, in which nothing moves. With this view, Schanuel's bound $n$ and Ax's bound $n+h$ read the same, namely the number of independent arguments plus the dimension of the family. The two statements still differ in the field over which transcendence degree is counted. For numbers it is $\Q$, and for power series it is $\C$, because the coefficients of power series are arbitrary complex numbers.

In the right column the same two settings appear.
\begin{enumerate}
\item[(N)] \emph{Numbers.} The arguments are elements $u_1,\ldots,u_n$ of $\C_\infty$, which form a family of dimension $h=0$, and transcendence degree is counted over $B=k$.
\item[(F)] \emph{Functions.} The arguments are power series without constant term over an algebraically closed field $\Omega$ containing $k$, as in Theorem~\ref{thm:carlitz-ax}. They describe a family of some dimension $h$, and transcendence degree is counted over $B=\Omega$.
\end{enumerate}
The full theorem allows more in setting (N). There an argument may be a fixed element of $\C_\infty$ plus a power series, for example the two arguments $u+x$ and $x$, where $u\in\C_\infty$ is fixed and $x$ is a power series. Then $h$ is the dimension of the moving part, and transcendence degree is still counted over $k$. Such mixed families occur naturally when a fixed number is studied by deforming it. The reader may keep the simple case $h=0$ in mind for setting (N).

\section{The inequality for Carlitz exponentials}

We state the inequality first for the Carlitz exponential and its hyperderivatives. To each argument $\xi_i$ we attach a length $l_i\geq1$, which is the number of values $e_C^{[a]}(\xi_i)$ with $0\leq a<l_i$ that we include. For $j\geq1$ we write $d_j$ for the largest number of elements among the arguments $\xi_i$ with $l_i\geq j$ that are linearly independent over $k$.

\begin{theorem}[{Todorov \cite[Corollary~3]{todorov2026unified}}]\label{thm:unified-carlitz}
Let $\xi_1,\ldots,\xi_n$ be arguments in setting \textup{(N)} or \textup{(F)}, moving in a family of dimension $h$, with base field $B$, and let $l_1,\ldots,l_n\geq1$. Then
\begin{equation*}
 \operatorname{trdeg}_BB\bigl(\xi_i,\ e_C^{[a]}(\xi_i):1\leq i\leq n,\ 0\leq a<l_i\bigr)\geq h+\sum_{j\geq1}d_j.
\end{equation*}
\end{theorem}

When the arguments are linearly independent over $k$ and all lengths are equal to $l$, every $d_j$ with $j\leq l$ equals $n$, and the bound is $h+ln$. Each independent argument contributes one unit for each of its $l$ values, and the family contributes its dimension. Some special cases are the following.
\begin{itemize}
\item Setting (N), $h=0$, all lengths $1$. This is Denis's conjecture, Theorem~\ref{thm:denis}.
\item Setting (N), $h=0$, all lengths $N+1$. This is Denis's conjecture with derivatives, Theorem~\ref{thm:denis-der}, for every $N$.
\item Setting (F), all lengths $1$. This is Ax-Schanuel for the Carlitz exponential, Theorem~\ref{thm:carlitz-ax}.
\end{itemize}
The full theorem also allows the Carlitz exponentials $e_r$ of the fields $\F_{q^r}(\theta)$ for several $r$ at once, with independence of the arguments of each $e_r$ counted over $\F_{q^r}(\theta)$.

\section{Drinfeld modules of every rank}

The general form of the theorem allows any finite list of Drinfeld modules $\phi_1,\ldots,\phi_n$ with coefficients in $\overline k$, one for each argument. Its statement has to account for every source of algebraic relations. These are linear relations among the arguments over the endomorphism fields, relations with periods, morphisms between different modules, and an effect of the map $x\mapsto x^p$ that has no twin in characteristic $0$. The values it includes are the exponentials together with related functions called quasi-periodic functions, and their derivatives. We give only the simplest case, that of a single module and its exponential.

\begin{theorem}[{Todorov \cite[Corollary~4]{todorov2026unified}}]\label{thm:unified-single}
Let $\phi$ be a Drinfeld module with coefficients in $\overline k$, with endomorphism field $E$. Let $\xi_1,\ldots,\xi_n$ be arguments in setting \textup{(N)} or \textup{(F)}, moving in a family of dimension $h$, with base field $B$, and let $m$ be the largest number of elements among $\xi_1,\ldots,\xi_n$ that are linearly independent over $E$. Then
\begin{equation*}
 \operatorname{trdeg}_BB\bigl(\xi_i,\ e_\phi(\xi_i):1\leq i\leq n\bigr)\geq h+m.
\end{equation*}
\end{theorem}

The count uses the endomorphism field $E$, as the seventh chapter predicted. For numbers, a proof of this inequality was also proposed by Baker \cite[Theorem~A]{baker2026rank}.

\section{Consequences}

Because the arguments in Theorem~\ref{thm:unified-carlitz} are arbitrary, the inequality can be applied to its own outputs. Schanuel's conjecture implies that $e$, $e^e$, $e^{e^e},\ldots$ are algebraically independent. The twin statement is the following.

\begin{corollary}\label{cor:iterated}
Let $z_0=1$ and $z_{i+1}=e_C(z_i)$ for $i\geq0$. Then $z_1,\ldots,z_n$ are algebraically independent over $k$ for every $n\geq1$.
\end{corollary}

\begin{proof}
We argue by induction on $n$. For $n=1$ the statement says that $z_1=e_C(1)$ is transcendental, which is Wade's theorem. Suppose that $z_1,\ldots,z_{n-1}$ are algebraically independent. Then $1,z_1,\ldots,z_{n-1}$ are linearly independent over $k$, because a linear relation $c_0+c_1z_1+\cdots+c_{n-1}z_{n-1}=0$ with some $c_j\neq0$ for $j\geq1$ would be an algebraic relation, and if all $c_j$ with $j\geq1$ vanish then $c_0=0$ as well. We apply Denis's conjecture, the case of Theorem~\ref{thm:unified-carlitz} with $h=0$ and all lengths $1$, to the $n$ arguments $z_0,\ldots,z_{n-1}$. Their values are $z_1,\ldots,z_n$, so
\begin{equation*}
 \operatorname{trdeg}_kk(z_0,\ldots,z_{n-1},z_1,\ldots,z_n)\geq n.
\end{equation*}
The field on the left is $k(z_1,\ldots,z_n)$, because $z_0=1$. It is generated by $n$ elements and has transcendence degree at least $n$, so these elements are algebraically independent.
\end{proof}

Taking periods among the arguments gives results on $\widetilde\pi$. For instance, $\widetilde\pi$ and all its hyperderivatives, together with the values $e_C^{[a]}(\alpha_i)$ at algebraic arguments $\alpha_i$ that are linearly independent over $k$, are algebraically independent over $k$. This contains the theorem of Maurischat and the results on $e_C(1)$ and $\widetilde\pi$ from the sixth and eighth chapters.

\section{The idea of the proof}

The proof has two halves. The first half moves the problem from numbers to functions, where it becomes easier, as Ax's theorem suggests. The second half solves the problem for functions.

The functions are introduced by a new variable $t$. For an argument $u$, the \emph{Anderson generating function} of the Carlitz module is the power series
\begin{equation*}
 f_u(t)=\sum_{b\geq0}e_C\Bigl(\frac u{\theta^{b+1}}\Bigr)t^b.
\end{equation*}
Its coefficients are the values of $e_C$ at $u/\theta$, $u/\theta^2$, $u/\theta^3$, and so on. We write $\sigma f_u$ for the series obtained by raising every coefficient of $f_u$ to the power $q$.

\begin{lemma}\label{lem:anderson}
The Anderson generating function satisfies
\begin{equation*}
 \sigma f_u=(t-\theta)f_u+e_C(u).
\end{equation*}
\end{lemma}

\begin{proof}
We compare the coefficients of $t^b$, and we write $w=u/\theta^{b+1}$. On the left the coefficient is $e_C(w)^q$. On the right it is $e_C(\theta w)-\theta e_C(w)$, where for $b=0$ the term $e_C(\theta w)=e_C(u)$ comes from the constant $e_C(u)$ and for $b\geq1$ it comes from $t\,f_u$. These agree by the equation $e_C(\theta w)=\theta e_C(w)+e_C(w)^q$ of Theorem~\ref{thm:carlitz-properties}.
\end{proof}

The numbers $u$ and $e_C(u)$ can be recovered from $f_u$ by setting $t=\theta$. Expanding each $e_C(u/\theta^{b+1})$ as a series and summing the geometric series in $t$ gives
\begin{equation*}
 f_u(t)=\sum_{j\geq0}\frac{u^{q^j}}{D_j}\cdot\frac1{\theta^{q^j}-t}.
\end{equation*}
The term with $j=0$ is $u/(\theta-t)$, whose denominator vanishes at $t=\theta$. In $\sigma f_u$ every coefficient is raised to the power $q$, which turns each denominator $\theta^{q^j}-t$ into $\theta^{q^{j+1}}-t$. So no denominator of $\sigma f_u$ vanishes at $t=\theta$, and the rule $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$ shows that its value there is $e_C(u)-u$. So the numbers we care about are values of functions at the point $t=\theta$.

This is where the difficulty lies. Algebraic independence of functions does not survive evaluation at a point in general. For example, multiplying a function by $t-\theta$ keeps it independent of other functions, but makes its value at $\theta$ equal to $0$. Lemma~\ref{lem:anderson} provides the extra structure that saves the argument. Applying $\sigma$ repeatedly determines, from the pair $(u,e_C(u))$, the values of the same function at all the points
\begin{equation*}
 \theta,\ \theta^{1/q},\ \theta^{1/q^2},\ \ldots,
\end{equation*}
the backward Frobenius orbit of $\theta$. The point $\theta^{1/q^N}$ has size $q^{1/q^N}$, so these points come closer and closer to the set of elements of size $1$ without ever reaching it, as Figure~\ref{fig:frobenius-orbit} shows.

\begin{figure}[ht]
\centering
\includegraphics{figures/frobenius_orbit.pdf}
\caption{The points $\theta,\theta^{1/2},\theta^{1/4},\ldots$ of the backward Frobenius orbit for $q=2$, placed according to the logarithm of their size.}\label{fig:frobenius-orbit}
\end{figure}

Baker proposed that these points are generic enough that a hypothetical algebraic relation among the numbers would force an algebraic relation among the functions \cite[Section~1.2]{baker2026frobenius}. Todorov's proof extends this to families of every dimension, where the new ingredient is a way to reduce a family to an isolated point without losing its dimension. The result is a transfer theorem, which says that the transcendence degree of the numbers is at least $h$ plus the transcendence degree of the generating functions.

The second half computes the transcendence degree of the generating functions. For a general Drinfeld module this uses the symmetries of the equations $\phi_{T^b}(y)=e_\phi(u)$, whose solutions include the values $e_\phi(u/\theta^b)$, the coefficients of the generating functions. Here two deep published theorems enter. The first is Pink's open image theorem \cite[Theorem~0.2]{pink1997}, which says that these symmetries are as many as the endomorphisms allow. The second is the Tate conjecture for Drinfeld modules, proved by Taguchi and by Tamagawa \cite{taguchi1995,taguchi1996,tamagawa1994}, which describes the morphisms between different modules. For the Carlitz exponentials of several ranks there is an elementary proof by difference equations.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
$n!=n\cdot(n-1)!$ & $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$\\
$e^z=\sum z^n/n!$ & $e_C(z)=\sum z^{q^j}/D_j$\\
$e^{z+w}=e^ze^w$ & $e_C(z+w)=e_C(z)+e_C(w)$\\
$e^{nz}=(e^z)^n$ & $e_C(a(\theta)z)=C_a(e_C(z))$\\
$e=\sum1/n!$ & $e_C(1)=\sum1/D_j$\\
periods $2\pi i\Z$, where $e^z=1$ & periods $\F_q[\theta]\widetilde\pi$, where $e_C(z)=0$\\
roots of unity $e^{2\pi im/n}$ & roots of $C_a$, the values $e_C(b(\theta)\widetilde\pi/a(\theta))$\\
lattices in $\C$ of rank $1$ and $2$ & period lattices of every rank $r$\\
elliptic curves & Drinfeld modules of rank $2$\\
complex multiplication & endomorphism field $E_\phi$\\
numbers cannot be differentiated & hyperderivatives $\partial^{[s]}$ in $\theta$\\
$\frac d{dz}e^z=e^z$ & $\frac d{dz}e_C(z)=1$\\
Schanuel's conjecture & Denis's conjecture, also with derivatives\\
Ax's theorem & Ax-Schanuel for $e_C$\\
bound $n$ for numbers, $n+h$ for families & one bound $h+\sum_jd_j$ for both\\
$e,e^e,e^{e^e},\ldots$ independent & $e_C(1),e_C(e_C(1)),\ldots$ independent\\
\end{twintable}

%% file: chapters/11-intersections.tex
\chapter{Unlikely intersections}\label{ch:intersections}

The previous chapters were about algebraic relations among values of exponential functions. This chapter turns to a geometric question that grew out of them. When two shapes defined by polynomial equations meet, how large should their intersection be, and what does it mean when it is larger? The answer is predicted by the Zilber-Pink conjecture, and Ax-Schanuel theorems are the main tool for proving parts of it. We end with the weak Zilber-Pink theorem for Drinfeld modules and a short account of how the recent results came about.

\section{Expected dimensions}

An \emph{algebraic variety} is a set of points defined by polynomial equations. A line in the plane is defined by one linear equation, a circle by $x^2+y^2=1$, and a surface in space by one equation in three variables. Each variety has a dimension. Points have dimension $0$, curves have dimension $1$ and surfaces have dimension $2$.

Two lines in the plane usually meet in a point. Two curves in space usually do not meet at all, since a small push separates them. A curve and a surface in space usually meet in finitely many points. In each case the expected dimension of the intersection of a variety $V$ of dimension $a$ and a variety $Y$ of dimension $b$, inside a space of dimension $n$, is
\begin{equation*}
 a+b-n.
\end{equation*}
For two lines in the plane this is $1+1-2=0$, a point. For two curves in space it is $1+1-3=-1$, and a negative expected dimension means that we expect no intersection at all. An intersection that is larger than expected is called \emph{unlikely}, or \emph{atypical}. Two curves in space that do meet are an example. The theme of this chapter is that unlikely intersections with special varieties happen only for a structural reason.

\section{Roots of unity on curves}

We work in the set of pairs $(x,y)$ of nonzero complex numbers, which has dimension $2$. A point $(x,y)$ is a \emph{torsion point} if both $x$ and $y$ are roots of unity. There are infinitely many torsion points, but each of them is a single point of dimension $0$. For a curve $V$ and a single torsion point, the expected dimension of the intersection is $1+0-2=-1$. So a curve is not expected to contain any given torsion point, and one may ask how many torsion points a curve can contain.

\begin{proposition}\label{prop:x-plus-y}
The curve $x+y=1$ contains exactly two torsion points, namely $(e^{i\pi/3},e^{-i\pi/3})$ and $(e^{-i\pi/3},e^{i\pi/3})$.
\end{proposition}

\begin{proof}
A root of unity $\zeta$ satisfies $|\zeta|^n=|\zeta^n|=1$ for some $n\geq1$, so $|\zeta|=1$. If $(x,y)$ is a torsion point on the curve, then $|x|=1$ and $|1-x|=|y|=1$. So $x$ lies on the circle of radius $1$ around $0$ and on the circle of radius $1$ around $1$. As Figure~\ref{fig:two-circles} shows, these circles meet in exactly two points, $\frac12\pm\frac{\sqrt3}2i=e^{\pm i\pi/3}$. Both are roots of unity, since $(e^{\pm i\pi/3})^6=e^{\pm2\pi i}=1$, and $y=1-x$ is then the other one.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics{figures/two_circles.pdf}
\caption{The circles $|x|=1$ and $|1-x|=1$ meet in exactly two points.}\label{fig:two-circles}
\end{figure}

Some curves contain infinitely many torsion points. The curve $y=x^2$ contains $(\zeta,\zeta^2)$ for every root of unity $\zeta$. This curve is special. It is closed under multiplication of points, since $(x_1,x_1^2)\cdot(x_2,x_2^2)=(x_1x_2,(x_1x_2)^2)$, and it contains the inverse $(x^{-1},x^{-2})$ of each of its points $(x,x^2)$. A set of pairs with these two properties is called a \emph{subgroup}. Lang proved in 1965 that this is the only way it can happen \cite{lang1965}. A curve that is irreducible, meaning that it is not the union of two smaller curves, contains infinitely many torsion points only if it is defined by an equation
\begin{equation*}
 x^ay^b=\zeta,
\end{equation*}
with integers $a$ and $b$, not both zero, and a root of unity $\zeta$. Such a curve is the translate of a subgroup by a torsion point.

There is a reason why these curves appear, which links back to Ax's theorem. Through the exponential function, a pair $(x,y)=(e^{z_1},e^{z_2})$ corresponds to a pair $(z_1,z_2)$, and the equation $x^ay^b=1$ corresponds to the linear equation $az_1+bz_2\in2\pi i\Z$ with rational coefficients. The special curves are the images of rational lines, which are exactly the structures that Ax's theorem allows.

This can also be seen in a picture. Writing $x=e^{2\pi is}$ and $y=e^{2\pi it}$ with $s,t$ between $0$ and $1$, the pairs with $|x|=|y|=1$ become the points $(s,t)$ of a square, and the torsion points become the points with rational coordinates. In these coordinates the curve $y=x^2$ becomes the line $t=2s$, read modulo $1$, which passes through infinitely many rational points. The curve $x+y=1$ meets the square only in the two points of Proposition~\ref{prop:x-plus-y}. Figure~\ref{fig:torsion-square} shows both.

\begin{figure}[ht]
\centering
\includegraphics{figures/torsion_square.pdf}
\caption{Torsion points with denominator $12$ in the coordinates $(s,t)$. The curve $y=x^2$ is a line through many of them, while $x+y=1$ contributes only the two black squares.}\label{fig:torsion-square}
\end{figure}

\section{The Zilber-Pink conjecture}

The same picture makes sense in every dimension. In the set of $n$-tuples of nonzero complex numbers, the \emph{special subvarieties} are the translates by torsion points of the subgroups defined by equations of the form $x_1^{a_1}\cdots x_n^{a_n}=1$ with integer exponents. The torsion points are the special subvarieties of dimension $0$.

Zilber \cite{zilber2002}, Bombieri, Masser and Zannier \cite{bmz2007}, and Pink \cite[Section~1]{pink2005} proposed independently a far-reaching generalization of Lang's theorem, now called the Zilber-Pink conjecture. We state it informally. Let $V$ be an irreducible variety that is not contained in a proper special subvariety. Then the points where $V$ meets special subvarieties of dimension less than $n-\dim V$, which are unlikely intersections, lie on finitely many smaller varieties inside $V$. For a curve in the plane, the special subvarieties of dimension less than $2-1=1$ are the torsion points, and the conjecture says that the curve contains only finitely many of them. This is Lang's theorem. The conjecture also has versions for other spaces in place of tuples of nonzero complex numbers, such as products of elliptic curves, and it is open in general.

\section{The weak form and Ax-Schanuel}

The full conjecture concerns intersections with special subvarieties, which are translates by torsion points. It mixes geometry with arithmetic, because torsion points are special numbers. If we allow translates by arbitrary points, the arithmetic disappears and only the geometry of the exponential function remains. This gives a weaker statement, which Zilber proved for tuples of nonzero complex numbers, with a version for more general groups due to Kirby \cite{zilber2002,kirby2009}. For an algebraic family of varieties, it says that all atypical intersections with translates of subgroups lie in translates of finitely many proper subgroups. One finite list serves the whole family.

The proof deduces this weak Zilber-Pink statement from Ax's theorem. The step in between is a uniform version of Ax's theorem, in which one finite list of sets defined by linear equations with rational coefficients works for all members of a family at once. Ax-Schanuel theorems are therefore the functional half of the theory of unlikely intersections. The arithmetic half, which concerns torsion points, needs additional tools, such as counting rational points and bounds for heights.

\section{Drinfeld modules}

All of these notions have twins for Drinfeld modules. Let $\phi_1,\ldots,\phi_n$ be Drinfeld modules with coefficients in $\overline k$. Their product $G$ is the set of $n$-tuples of elements of $\C_\infty$, on which a polynomial $a\in\F_q[T]$ acts by $(x_1,\ldots,x_n)\mapsto(\phi_{1,a}(x_1),\ldots,\phi_{n,a}(x_n))$. Its exponential applies $e_{\phi_i}$ to the $i$-th coordinate. The torsion points are the tuples whose coordinates are roots of polynomials $\phi_{i,a}$, the twins of roots of unity from the seventh chapter. The twins of subgroups are the \emph{special subgroups}, the images under the exponential of linear subspaces defined by equations with coefficients in the endomorphism fields.

Scanlon proved the twin of Lang's theorem for powers of a single Drinfeld module \cite{scanlon2002}. Brownawell and Masser proved unlikely intersection theorems for curves in products of three Carlitz modules and conjectured the general case \cite{brownawellmasser2022}. Binyamini, Novikov and Saettone treated products of two Drinfeld modules of equal rank by counting methods, when $q$ is odd \cite[Theorem~A]{bns2026pilazannier}.

In 2026, Todorov proved the twin of the weak Zilber-Pink statement for products of Drinfeld modules of arbitrary ranks \cite{todorov2026wzp}.

\begin{theorem}[{Todorov \cite[Theorem~B]{todorov2026wzp}}]\label{thm:wzp}
Let $(U_c)$ be an algebraic family of irreducible subvarieties of a product $G$ of Drinfeld modules with coefficients in $\overline k$. There is a finite list of proper special subgroups such that every atypical component of an intersection of some $U_c$ with a translate of a special subgroup lies in a translate of a subgroup from the list.
\end{theorem}

As in characteristic $0$, the theorem is deduced from a uniform Ax-Schanuel theorem, which in turn rests on the inequality of the tenth chapter for families. The proof cannot use the derivatives on which the arguments of Zilber and Kirby rest, because derivatives fail in characteristic $p$. In their place it uses Hasse-Schmidt derivations. A Hasse-Schmidt derivation attaches to each element $f$ a whole sequence of derived elements, arranged as a series $f+\delta_1(f)w+\delta_2(f)w^2+\cdots$, exactly like the expansion $f(\theta+w)$ of the eighth chapter. To obtain one finite list for a whole family, the proof combines infinitely many members of the family into one object by a construction from logic called an ultraproduct.

Two further results of the same paper show where the boundary lies. Every curve in a product of Drinfeld modules that is mapped into itself by the action of a nonconstant polynomial $a\in\F_q[T]$ is a translate of a special subgroup by a torsion point. This is the twin of the classical fact that an irreducible curve of pairs of nonzero complex numbers that is mapped into itself by $(x,y)\mapsto(x^n,y^n)$ for some integer $n\geq2$ is a translate of a subgroup by a torsion point. And the theorem fails if the linear term $\theta x$ in the definition of a Drinfeld module is removed, as in the rule $x\mapsto x^q$. In that setting, called special characteristic, the Frobenius map creates infinitely many subgroups, and no finite list can account for them. The full Zilber-Pink conjecture for Drinfeld modules, with torsion translates and without the weak form, remains open.

\section{A month in December 2026}

The new results described in the last chapters were all obtained within a few weeks. On 9 December 2026, Todorov posted the proof that $e_C(1)$ and $\widetilde\pi$ are algebraically independent for every $q$ \cite{todorov2026factorial}. Two days later, on 11 December, OpenAI released its proof of Schanuel's conjecture, which gives the algebraic independence of $e$ and $\pi$ \cite{openai2026schanuel}. So the twin of the old question about $e$ and $\pi$ was answered in the right column a few days before the original question was answered in the left column.

The Ax-Schanuel theorem for the Carlitz exponential was obtained independently and concurrently by Baker \cite{baker2026quasiminimality} and by Todorov, whose paper of 22 December also covers several ranks and all hyperderivatives \cite{todorov2026ax}. In the meantime, Baker had proposed a proof of Denis's conjecture based on the genericity of the backward Frobenius orbit \cite{baker2026frobenius}. Building on this principle, Todorov posted on 22 December the general inequality of the tenth chapter, which contains Denis's conjecture with derivatives of every order \cite{todorov2026unified}. Two days later, on 24 December, followed the uniform Ax-Schanuel theorem and the weak Zilber-Pink theorem for Drinfeld modules \cite{todorov2026wzp}.

\section{The table so far}

\begin{twintable}{Integers and fractions}{Polynomials and rational functions}
$\Z$ & $\F_q[\theta]$\\
$\Q$ & $k=\F_q(\theta)$\\
$\R$, decimal expansions & $k_\infty=\F_q((1/\theta))$, expansions in $1/\theta$\\
$\C$, one step from $\R$ & $\C_\infty$, two steps from $k_\infty$\\
algebraic numbers $\overline\Q$ & algebraic elements $\overline k$\\
characteristic $0$ & characteristic $p$\\
division with remainder & division with remainder\\
primes & monic irreducible polynomials\\
unique factorization & unique factorization\\
size $|a|$ & size $|x|=q^N$ for leading term $a_N\theta^N$\\
$|a+b|\leq|a|+|b|$ & $|a+b|\leq\max(|a|,|b|)$\\
series can diverge with small terms & series converge when terms become small\\
intervals can overlap partially & discs are nested or disjoint\\
Liouville's theorem & Liouville's theorem\\
Liouville's number $\sum10^{-n!}$ & its twin $\sum\theta^{-n!}$\\
Roth's theorem & Roth's theorem fails\\
$n!=n\cdot(n-1)!$ & $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$\\
$e^z=\sum z^n/n!$ & $e_C(z)=\sum z^{q^j}/D_j$\\
$e^{z+w}=e^ze^w$ & $e_C(z+w)=e_C(z)+e_C(w)$\\
$e^{nz}=(e^z)^n$ & $e_C(a(\theta)z)=C_a(e_C(z))$\\
$e=\sum1/n!$ & $e_C(1)=\sum1/D_j$\\
periods $2\pi i\Z$, where $e^z=1$ & periods $\F_q[\theta]\widetilde\pi$, where $e_C(z)=0$\\
roots of unity $e^{2\pi im/n}$ & roots of $C_a$, the values $e_C(b(\theta)\widetilde\pi/a(\theta))$\\
lattices in $\C$ of rank $1$ and $2$ & period lattices of every rank $r$\\
elliptic curves & Drinfeld modules of rank $2$\\
complex multiplication & endomorphism field $E_\phi$\\
numbers cannot be differentiated & hyperderivatives $\partial^{[s]}$ in $\theta$\\
$\frac d{dz}e^z=e^z$ & $\frac d{dz}e_C(z)=1$\\
Schanuel's conjecture & Denis's conjecture, also with derivatives\\
Ax's theorem & Ax-Schanuel for $e_C$\\
bound $n$ for numbers, $n+h$ for families & one bound $h+\sum_jd_j$ for both\\
$e,e^e,e^{e^e},\ldots$ independent & $e_C(1),e_C(e_C(1)),\ldots$ independent\\
Lang's theorem on roots of unity & Scanlon's theorem on torsion\\
subgroups $x^ay^b=1$ & special subgroups\\
weak Zilber-Pink (Zilber, Kirby) & weak Zilber-Pink for Drinfeld modules\\
Zilber-Pink conjecture & Zilber-Pink conjecture, open\\
\end{twintable}

%% file: chapters/12-lean.tex
\chapter{How the results are checked}\label{ch:lean}

The papers behind the last six chapters are long, and their proofs combine many steps from different parts of mathematics. A reader may fairly ask how we know that they are correct. Traditionally the answer is that other mathematicians read the proof and check it, a process called refereeing. This works well, but it is slow, and errors can survive it. Wiles announced a proof of Fermat's Last Theorem in 1993, a gap was found in it, and the repair, together with Taylor, took more than a year. This chapter describes a second kind of check, in which a computer verifies every step of a proof.

\section{Proof assistants}

A \emph{proof assistant} is a computer program in which definitions, theorems and proofs are written in a precise formal language. The program accepts a proof only if every step follows from the previous ones by the rules of logic. The part of the program that does this checking, called the \emph{kernel}, is small, so that it can itself be inspected carefully. Once the kernel accepts a proof, the only remaining question is whether the formal statement says what we mean.

The results of Todorov described in these notes have been checked in the proof assistant Lean \cite{demoura2021lean4}. It comes with a large shared library of formalized mathematics called Mathlib \cite{mathlib2020}, which contains the basic theory of fields, polynomials, power series, limits and much more. A new formalization builds on this library and adds the definitions and proofs that are not yet in it.

\section{Three small examples}

The first example is Theorem~\ref{thm:frobenius}, the identity $(a+b)^p=a^p+b^p$ in characteristic $p$. In Lean it reads as follows.
\begin{Verbatim}
theorem frobenius_add (K : Type) [Field K] (p : ℕ) [Fact p.Prime]
    [CharP K p] (a b : K) : (a + b) ^ p = a ^ p + b ^ p :=
  add_pow_char a b p
\end{Verbatim}
The first two lines are the statement. They say that $K$ is a field, that $p$ is a prime number, that $K$ has characteristic $p$, and that $a$ and $b$ are elements of $K$. The part after the colon is the claim. The last line is the proof. It refers to a theorem called \texttt{add\_pow\_char} that is already in Mathlib.

The second example is Lemma~\ref{lem:no-zero-divisors}, which says that in a field $ab=0$ forces $a=0$ or $b=0$. Here the proof is written out step by step, following the proof of the second chapter.
\begin{Verbatim}
theorem no_zero_divisors (K : Type) [Field K] (a b : K)
    (h : a * b = 0) : a = 0 ∨ b = 0 := by
  by_cases ha : a = 0
  · left
    exact ha
  · right
    calc b = a⁻¹ * (a * b) := by field_simp
      _ = a⁻¹ * 0 := by rw [h]
      _ = 0 := by ring
\end{Verbatim}
The proof considers two cases. If $a=0$, the first alternative holds. Otherwise it shows $b=0$ by the chain of equations $b=a^{-1}(ab)=a^{-1}\cdot0=0$, and each link of the chain is justified by a short command.

The third example shows what happens when a claim is false. In a general field, $(a+b)^2=a^2+b^2$ is wrong, since the two sides differ by $2ab$.
\begin{Verbatim}
theorem wrong (K : Type) [Field K] (a b : K) :
    (a + b) ^ 2 = a ^ 2 + b ^ 2 := by
  ring
\end{Verbatim}
Lean rejects this proof and reports what is left to show:
\begin{Verbatim}
error: unsolved goals
⊢ a * b * 2 + a ^ 2 + b ^ 2 = a ^ 2 + b ^ 2
\end{Verbatim}
The leftover term $2ab$ is exactly the difference. In characteristic $2$ it vanishes, and the claim becomes Theorem~\ref{thm:frobenius} for $p=2$.

\section{What a check guarantees}

Every proof in Lean ultimately rests on a few basic principles, called \emph{axioms}, which play the role of the starting rules of mathematics. The standard ones are called \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}. They express that equivalent statements are equal, that one can form quotients, and the axiom of choice, and together they correspond to the foundations used in ordinary mathematics. Lean can list the axioms on which a theorem depends. For the three examples above, the first two depend exactly on the three standard axioms. An unfinished proof can be marked with the placeholder \texttt{sorry}, which Lean records as an extra axiom. A theorem whose axioms are among the standard three has a complete proof.

The remaining risk is that a formal statement says something different from what is intended, for instance because a definition was encoded incorrectly. To control this risk, each of these formalizations comes with a short file that states the main theorems together with every definition they use, written so that a human can read and audit it. A separate tool called Comparator then checks that the full development proves exactly these statements, with exactly these definitions, using only the three standard axioms. For example, the algebraic independence of $e_C(1)$ and $\widetilde\pi$ from the sixth chapter is stated as follows.
\begin{Verbatim}
theorem algebraicIndependent_expOne_fundamentalPeriod
    {E : Type*} [Field E] [Algebra (k F) E]
    (j : KInf F →ₐ[k F] E) (ρ : E)
    (hρ : ρ ^ (q F - 1) = -algebraMap (k F) E RatFunc.X) :
    AlgebraicIndependent (k F) ![j expOne, fundamentalPeriod j ρ]
\end{Verbatim}
Here \texttt{k F} is the field $k=\F_q(\theta)$, in which the variable $\theta$ is called \texttt{RatFunc.X}, and \texttt{KInf F} is $k_\infty$. The field $E$ is any field into which $k_\infty$ is embedded by $j$, for example $\C_\infty$. The element $\rho$ satisfies $\rho^{q-1}=-\theta$, as in Theorem~\ref{thm:carlitz-kernel}. The conclusion says that $e_C(1)$, called \texttt{expOne}, and the Carlitz period $\widetilde\pi$, called \texttt{fundamentalPeriod j ρ}, are algebraically independent over $k$.

\section{From the page to Lean}

Reading a formal statement next to its version in natural language shows how the two correspond. Denis's conjecture, Theorem~\ref{thm:denis}, says that if $u_1,\ldots,u_n\in\C_\infty$ are linearly independent over $k$, then
\begin{equation*}
 \operatorname{trdeg}_kk\bigl(u_1,\ldots,u_n,e_C(u_1),\ldots,e_C(u_n)\bigr)\geq n.
\end{equation*}
Its formal version, which is proved in the formalization of the general inequality of the tenth chapter, reads as follows.
\begin{Verbatim}
theorem denis_schanuel_conjecture {K : Type*} [NormedField K]
    [Algebra (RatFunc Fq) K] [CinfField Fq K] (n : ℕ) (u : Fin n → K)
    (hu : LinearIndependent (RatFunc Fq) u) :
    (n : Cardinal) ≤ Algebra.trdeg (RatFunc Fq)
      (IntermediateField.adjoin (RatFunc Fq)
        (Set.range u ∪ Set.range (fun i => carlitzHyperExp 0 (u i))))
\end{Verbatim}
The pieces match line by line. \texttt{RatFunc Fq} is the field $k=\F_q(\theta)$. The field $K$ plays the role of $\C_\infty$, and the condition \texttt{CinfField Fq K} asks that it have the properties of $\C_\infty$ that the proof uses, so the theorem holds for $\C_\infty$ and for every field like it. The list $u$ consists of $n$ elements of $K$, and \texttt{hu} is the hypothesis that they are linearly independent over $k$. The function \texttt{carlitzHyperExp 0} is $e_C^{[0]}=e_C$, the expression \texttt{IntermediateField.adjoin} forms the field $k(u_1,\ldots,u_n,e_C(u_1),\ldots,e_C(u_n))$, and \texttt{Algebra.trdeg} is its transcendence degree over $k$.

Some objects need a choice of representation, and the papers describe these choices in their sections on formal verification. A family of power series of dimension $h$ is represented by an algebraic object whose dimension is computed in Lean. A lower bound for a transcendence degree is often stated in the equivalent form that a certain number of the elements are algebraically independent, which is easier to use in proofs. Varieties are represented by the sets of points that satisfy their equations. A human reader still has to confirm that the formal definitions mean what the paper means. This is why the statements are collected in one short file, and why the correspondence between each paper and its formal statements was assessed several times with the help of AI models before the papers were posted.

Two of the deepest inputs of the tenth chapter are published theorems that have not yet been formalized, namely Pink's open image theorem and the Tate conjecture for Drinfeld modules. In the formalizations of the theorem for Drinfeld modules of every rank, Theorem~\ref{thm:unified-single}, of the uniform Ax-Schanuel theorem and of the weak Zilber-Pink theorem, they appear as explicit assumptions of the formal statements. The theorem for Carlitz exponentials, and with it Denis's conjecture, does not use them. Everything else is proved, including the function field version of Chebotarev's density theorem used for Ax-Schanuel in the ninth chapter.

\section{The Palomar registry}

A formalization is only useful to others if they can find it and trust that it has been checked. The Palomar registry is a public registry of machine-checked Lean formalizations. A formalization is submitted together with a description of its results, its sources, its human authors and maintainers, and the automated tools that were used to write it, since the registry admits only humans as authors. The registry checks the formalization independently and then records it as an entry with a permanent identifier and a version number. Each of the four formalizations behind these notes is registered there.
\begin{center}
\small
\begin{tabular}{lll}
\toprule
Paper & Lean source & Registry entry\\
\midrule
\href{https://hexagonmath.org/2612.00927}{Carlitz factorial series} \cite{todorov2026factorial} & \href{https://github.com/atodorov284/carlitz-independence}{carlitz-independence} & \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000044&version=2}{PALOMAR-2026-12-05-000044}\\
\href{https://hexagonmath.org/2612.05930}{Ax-Schanuel} \cite{todorov2026ax} & \href{https://github.com/atodorov284/carlitz-ax-schanuel}{carlitz-ax-schanuel} & \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-20-000106&version=2}{PALOMAR-2026-12-20-000106}\\
\href{https://hexagonmath.org/2612.05993}{Unified inequality} \cite{todorov2026unified} & \href{https://github.com/atodorov284/unified-drinfeld-schanuel}{unified-drinfeld-schanuel} & \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000297&version=1}{PALOMAR-2026-12-24-000297}\\
\href{https://hexagonmath.org/2612.07175}{Weak Zilber-Pink} \cite{todorov2026wzp} & \href{https://github.com/atodorov284/drinfeld-weak-zilber-pink}{drinfeld-weak-zilber-pink} & \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-25-000061&version=1}{PALOMAR-2026-12-25-000061}\\
\bottomrule
\end{tabular}
\end{center}

\section{The results of these notes in Lean}

The following tables list the main results of these notes that come from Todorov's papers, together with the names of their formal versions and the files in which they are proved. They are grouped by repository. The full name of a theorem consists of the namespace given in the heading of its group, followed by the name in the table. For example, the first entry is \texttt{Carlitz.algebraicIndependent\_expOne\_fundamentalPeriod}. Where two names are given, the suffixes \texttt{\_arith} and \texttt{\_rel} mark the settings (N) and (F) of the tenth chapter.

\newcommand{\leanrow}[3]{#1 & \path{#2}\newline{\footnotesize\color{black!55}\path{#3}}\\}
\newcommand{\leanrowtwo}[4]{#1 & \path{#2}, \path{#3}\newline{\footnotesize\color{black!55}\path{#4}}\\}
\newenvironment{leangroup}[3]
  {\par\medskip\noindent\href{https://github.com/atodorov284/#1}{\textbf{#1}}, namespace \texttt{#2}\par\nopagebreak\smallskip
   \renewcommand{\arraystretch}{1.5}\rowcolors{1}{white}{twinrow}%
   \xltabular{\textwidth}{>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}X}\toprule}
  {\bottomrule\endxltabular\par}

\begin{leangroup}{carlitz-independence}{Carlitz}{}
\leanrow{$e_C(1)$ and $\widetilde\pi$ algebraically independent, Chapter~\ref{ch:carlitz}}{algebraicIndependent_expOne_fundamentalPeriod}{CarlitzIndependence/Assembly/Theorem.lean}
\leanrow{$\widetilde\pi$, $e_C(1)$ and the hyperderivatives of $e_C(1)$, Chapter~\ref{ch:derivatives}}{corollary16_fundamentalPeriod}{CarlitzIndependence/Hyper/Corollary16Period.lean}
\end{leangroup}

\begin{leangroup}{carlitz-ax-schanuel}{CarlitzAxSchanuel}{}
\leanrow{Theorem~\ref{thm:carlitz-ax}}{carlitz_ax_schanuel}{CarlitzAxSchanuel/Main.lean}
\end{leangroup}

\begin{leangroup}{unified-drinfeld-schanuel}{UnifiedDrinfeldSchanuel}{}
\leanrow{Theorem~\ref{thm:denis}}{denis_schanuel_conjecture}{UnifiedDrinfeldSchanuel/Main.lean}
\leanrow{Theorem~\ref{thm:denis-der} for every $N$}{denis_schanuel}{UnifiedDrinfeldSchanuel/Main.lean}
\leanrow{Theorem~\ref{thm:denis-der} for $N=p-1$}{denis_schanuel_derivatives}{UnifiedDrinfeldSchanuel/Main.lean}
\leanrowtwo{Theorem~\ref{thm:unified-carlitz}}{carlitz_schanuel_arith}{carlitz_schanuel_rel}{UnifiedDrinfeldSchanuel/Results/Families.lean}
\leanrowtwo{Theorem~\ref{thm:unified-single}}{single_exp_arith}{single_exp_rel}{UnifiedDrinfeldSchanuel/Results/SingleAndTrees.lean}
\leanrow{Corollary~\ref{cor:iterated}}{iterated_exponentials}{UnifiedDrinfeldSchanuel/Results/Families.lean}
\end{leangroup}

\begin{leangroup}{drinfeld-weak-zilber-pink}{DrinfeldWeakZilberPink}{}
\leanrow{Theorem~\ref{thm:wzp}}{weakCIT}{DrinfeldWeakZilberPink/Main.lean}
\leanrow{Uniform Ax-Schanuel, Chapter~\ref{ch:intersections}}{UAS}{DrinfeldWeakZilberPink/Main.lean}
\leanrow{Invariant curves, Chapter~\ref{ch:intersections}}{invariant}{DrinfeldWeakZilberPink/Main.lean}
\leanrow{Failure in special characteristic, Chapter~\ref{ch:intersections}}{specialchar_counterexample}{DrinfeldWeakZilberPink/Main.lean}
\end{leangroup}

In the formal versions of Theorems~\ref{thm:unified-single} and~\ref{thm:wzp}, the two assumptions described above appear as the first arguments of the theorem. For example, the statement of \texttt{weakCIT} begins with \texttt{(hP : H\_Pink Fq) (hT : H\_Tate Fq)}, which are Pink's open image theorem and the Tate conjecture for Drinfeld modules.

\section{Formal proofs and human understanding}

The formalizations were written largely by AI agents, under the direction of the author, and a proof assistant made it possible to trust their output without reading every line. A formal proof establishes that a theorem is true. It does not by itself explain why it is true, which ideas make it work, or how it fits with the rest of mathematics. That is the purpose of the papers and of these notes. They are written for human readers, and the formal proofs stand behind them as a guarantee. We encourage readers to use AI in the same spirit, as a tool for understanding. An AI can recompute an example, explain a step in different words or find where an idea comes from. The reader can then check its answers against the text, the references and the formal proofs. Used in this way, it adds to the reader's own understanding of the mathematics.